\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,graphicx}
\usepackage[colorlinks=true,linkcolor=blue,urlcolor=blue,citecolor=blue]{hyperref}
\hypersetup{pdftitle={A 7/8-approximation algorithm for MAX SAT without unit clauses},pdfauthor={Communicated by Joshua Brakensiek, Neng Huang, Aaron Potechin, and Uri Zwick}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\bv}{\boldsymbol{v}}
\newcommand{\bg}{\boldsymbol{g}}
\newcommand{\bt}{\boldsymbol{t}}
\newcommand{\bZ}{\boldsymbol{Z}}
\newcommand{\cC}{{\mathcal C}}
\newcommand{\val}{\mathrm{val}}
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\SDP}{\mathrm{SDP}}
\newcommand{\EQ}{\;=\;}
\newcommand{\LE}{\;\le\;}
\newcommand{\GE}{\;\ge\;}
\newcommand{\LT}{\;<\;}
\newcommand{\GT}{\;>\;}
\newcommand{\NE}{\;\ne\;}
\newcommand{\DEQ}{\;\mathrel{:=}\;}
\newcommand{\APX}{\;\approx\;}
\newcommand{\SIM}{\;\sim\;}
\newcommand{\IN}{\;\in\;}
\newcommand{\NOTIN}{\;\notin\;}
\newcommand{\eps}{\varepsilon}
\newcommand{\E}{\mathbb E}

\renewcommand{\Pr}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\N}{\mathcal N}
\newcommand{\R}{\mathbb R}

\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1}\enspace}

\allowdisplaybreaks[2]
\title{\vspace{-1.45em}A~$\frac78$-approximation algorithm for MAX SAT\\ without unit clauses\\[0.4em]
{\Large\itshape Communicated by}\vspace{-0.65em}}
\author{\footnotesize Joshua Brakensiek\thanks{University of California, Berkeley. Email: \texttt{josh.brakensiek@berkeley.edu}.}
\and \footnotesize Neng Huang\thanks{TU Dresden. Email: \texttt{neng.huang@tu-dresden.de}.}
\and \footnotesize Aaron Potechin\thanks{University of Chicago. Email: \texttt{potechin@uchicago.edu}.}
\and \footnotesize Uri Zwick\thanks{Blavatnik School of Computer Science and AI, Tel Aviv University, Israel. Email: \texttt{zwick@tau.ac.il}.}}
\date{Preliminary version, December 25, 2026}
\begin{document}
\maketitle
\vspace{-1.55em}
\begin{abstract}
We give a randomized polynomial-time~$\frac78$-approximation algorithm for weighted MAX SAT without unit clauses. The algorithm can be derandomized using standard techniques. Clause lengths are unbounded. On satisfiable instances, unit propagation gives the same guarantee even in the presence of unit clauses. For general weighted MAX SAT we give a simple~$0.8555849$-approximation and announce a~$0.8708$-approximation obtained in separate work.

Consequently, for every set~$K$ of clause lengths with~$3\in K$ and~$1\notin K$, the integrality ratio of the basic SDP for \mbox{MAX~$K$-SAT} is exactly~$\frac78$. We have also shown that this ratio is strictly below~$\frac78$ for~$K=\{1,4\}$.

Our rounding uses the same threshold function for all variables. The analysis reduces local distributions to trees and, for clauses of length at least six, the remaining estimates to one-dimensional Gaussian integrals. The proof is computer-assisted.
\end{abstract}

{\small\noindent\textbf{AI disclosure.} We used AI systems extensively in developing the mathematical arguments and the computer-assisted proof. OpenAI Codex wrote almost the entire first draft, incorporating feedback and suggestions from the authors over many rounds of revision. Section~\ref{sec:provenance} describes the work and the checks completed so far. Human review is in progress. We plan to prepare a more polished version after this review.\par}

\section{Introduction}
A random assignment satisfies a clause of length~$k$ with probability~$1-2^{-k}$. Thus, if all clauses have length at least three, a random assignment already satisfies, in expectation, at least a~$\frac78$ fraction of their total weight. What happens if we also allow clauses of length two? Each such clause is satisfied with probability only~$\frac34$. We would like to use information about the instance to do better on these clauses while retaining the guarantee on the longer ones. The same variable can of course occur in clauses of many different lengths, with either sign.

For a set~$K$ of positive integers, MAX~$K$-SAT is the restriction of MAX SAT to clauses whose lengths belong to~$K$. As usual, MAX~$k$-SAT stands for MAX~$\{1,\ldots,k\}$-SAT. In particular, MAX~$3$-SAT and MAX~$\{3\}$-SAT are different problems. Karloff and Zwick~\cite{KZ97} and Zwick~\cite{zwick02} obtained the ratio~$\frac78$ for MAX~$3$-SAT. Halperin and Zwick~\cite{HZ01} gave numerical evidence for this ratio for MAX~$\{2,3,4\}$-SAT. We obtain it for every set of lengths that excludes~$1$.

\subsection{Our results}
Let~$I$ be an instance with variable set~$V$, clause set~$\cC$, and nonnegative rational weights~$w_C$. A clause is nonempty and contains distinct literals and no pair~$x,\neg x$. Repetitions are removed and the weight of tautologies is counted separately. All lengths refer to the resulting clauses. Write~$\val_I(A)$ for the weight satisfied by an assignment $A:V\to\{0,1\}$ and $\OPT(I)=\max_A\val_I(A)$. Let
\[
 W(I) \EQ \sum_{C\in\cC}w_C,\qquad
 W_{\ne 3}(I) \EQ \sum_{C\in\cC:\,|C|\ne3}w_C,\qquad
 \eps_0 \EQ \frac1{20\,000}.
\]
\begin{theorem}\label{thm:main}
There is a randomized polynomial-time algorithm which, given any instance~$I$ of MAX SAT without unit clauses, returns an assignment~$A$ satisfying
\[
 \E[\val_I(A)] \GE \tfrac78\OPT(I)+\eps_0 W_{\ne 3}(I).
\]
\end{theorem}
We have made no attempt to optimize~$\eps_0$ in this proof. The instance in Theorem~\ref{thm:main} need not be satisfiable. In particular, for instances containing neither unit clauses nor clauses of length three, the approximation ratio is at least~$0.87505$.

The derandomization uses ideas of Mahajan and Ramesh~\cite{MR95}. We will give the details in the next version.

\begin{corollary}\label{cor:sat}
Given a satisfiable instance~$I$ of MAX SAT, possibly containing unit clauses, we can find in randomized polynomial time an assignment satisfying in expectation at least $\frac78 W(I)$.
\end{corollary}
\begin{proof}
As long as a unit clause is present, set its literal to true, remove all clauses satisfied by this choice, and delete false literals from the remaining clauses. Every satisfying assignment agrees with each choice, so an empty clause cannot be created. If the weight already satisfied is~$D$ and the residual instance is~$I'$, extending the assignment of Theorem~\ref{thm:main} gives expected weight at least
\[
 D+\tfrac78(W(I)-D)+\eps_0 W_{\ne3}(I').
\]
The lengths in the last term are measured after propagation.
\end{proof}

Already for clauses of length three, H{\aa}stad~\cite[Theorem~6.5]{H01} proved that, for every fixed~$\gamma>0$, it is NP-hard to distinguish satisfiable instances from those in which at most a~$\frac78+\gamma$ fraction of the clauses can be satisfied. Thus, unless~$\mathsf P=\mathsf{NP}$, no deterministic polynomial-time algorithm can improve the factor~$\frac78$ in either statement. The same conclusion applies to randomized algorithms that can be derandomized in polynomial time with an arbitrarily small loss in the guarantee.

\subsection{Relation to our upper bounds on approximation ratios}
In~\cite{BHPZ26} we considered the basic SDP relaxation of MAX SAT. Let~$\SDP(I)$ be its optimum and let
\[
 \alpha_K \EQ \inf_I\frac{\OPT(I)}{\SDP(I)},\qquad
 \alpha_k \EQ \alpha_{\{1,\ldots,k\}},
\]
where the infimum is over instances of MAX~$K$-SAT with positive total weight. In Section~4 and Table~1 of~\cite{BHPZ26} we showed that $\alpha_{\{1,3,4,5\}}\le 0.87418758$. Raghavendra's reduction~\cite[Theorem~1.1]{R08} and the Unique Games Theorem~\cite{OAI26} (see also~\cite{Mos26}) imply that it is NP-hard to approximate MAX~$\{1,3,4,5\}$-SAT within~$0.8742$. Thus the conclusion of~\cite[Theorem~1.1(a)]{BHPZ26} for MAX~$5$-SAT now requires only~$\mathsf P\ne\mathsf{NP}$.

We have also shown that $\alpha_{\{1,4\}}<\frac78$. By the same reduction, it is NP-hard to achieve a ratio of~$\frac78$ even when all clauses have length~$1$ or~$4$. We announced this result in~\cite[footnote~3]{BHPZ26}. The proof will appear in the next version of that paper.

To see the role of the unit clauses, consider the construction for MAX~$\{1,3,4,5\}$-SAT in~\cite[Section~4]{BHPZ26}. It uses two families of variables,~$X$ and~$Y$. The four clause types and their total weights are
\[
\begin{array}{c@{\quad}c@{\quad}c@{\quad}c}
\neg X & Y_1\vee Y_2\vee\neg Y_3 &
X_1\vee X_2\vee X_3\vee\neg Y &
Y_1\vee Y_2\vee Y_3\vee Y_4\vee Y_5\\
32&19&57&26.
\end{array}
\]
Deleting the unit clauses leaves an instance of weight~$102$ satisfied by setting all variables to true. Insisting on satisfying every unit clause forces all~$X$ variables to be false. Satisfying the mixed clauses then forces all~$Y$ variables to be false, falsifying all clauses of length five.

The SDP solution in~\cite{BHPZ26} gives full credit to every non-unit clause while still satisfying each unit clause locally with probability~$(1+a_X)/2$, where $a_X=(2+\sqrt{13})/9$ is the inner product of the vector of an~$X$ variable with~$\bv_0$. Its value is therefore $102+16(1+a_X)$. Each of its non-unit local distributions makes either exactly one literal true or all the literals true. These distributions are the simplest examples of the trees that arise in our analysis below.

Once unit clauses are excluded, even allowing clauses of length two and clauses of every length greater than five gives the following bound.
\begin{theorem}\label{thm:gap}
For every nonempty $K\subseteq\{2,3,\ldots\}$,
\[
 \alpha_K \EQ \tfrac78\quad\text{if }3 \IN K,\qquad
 \alpha_K \GE \tfrac78+\eps_0\quad\text{if }3 \NOTIN K.
\]
\end{theorem}
These SDP bounds use no complexity assumption. In particular,~$\alpha_{\{2,3,4,5\}}=\frac78$ whereas~$\alpha_5<\frac78$. Unit propagation does not extend Corollary~\ref{cor:sat} to arbitrary inputs with units. For example, the three clauses~$x$,~$\neg x\vee y$,~$\neg x\vee\neg y$ of respective weights~$1,2,2$ have optimum~$4$, whereas setting~$x$ to true leaves an optimum total score of only~$3$.

\lead{General MAX SAT.}
Deng~\cite[Theorem~1.2 and Corollary~1.3]{Deng26} recently gave a~$5/6$-approximation algorithm for general weighted MAX SAT. Our rounding gives a ratio of at least~$0.83837$ on unit clauses while retaining~$7/8$ on all longer clauses, relative to their SDP values. Mixing it with an independent rounding of Goemans and Williamson~\cite[Section~5]{GW94} gives a common ratio of~$0.8555849$. In separate work we obtain~$0.8708$ for all clause lengths using a single Gaussian rounding rule. Giving up the requirement of~$7/8$ on triples lets us choose a steeper threshold near the origin. Section~\ref{sec:general} proves the bound for the mixture and describes the new rule.

\subsection{Overview}
We first round all variables using a single Gaussian vector. We then flip each variable independently with probability~$1/13$. These flips bound the probability that a long clause is unsatisfied even when the Gaussian scores are strongly correlated. This settles all lengths from~$26$ onwards. The main difficulty is to exploit the consistency of the SDP solution at the remaining lengths.

We fix a clause and ask which local distribution makes it hardest to satisfy. Uncrossing the sets of true literals gives a tree. If the probability that a given literal is the only true one is small enough, we delete it and use a bound for the shorter clause. Otherwise we have a lower bound on every singleton probability. For up to five leaves we can enumerate the tree shapes. A single tight example on three leaves explains the derivative of our threshold function at the origin. To handle larger trees, we distinguish a literal of largest marginal and construct Gaussian increments on the pruned tree. Applying H\"older's inequality at each node reduces the analysis to one cut on one path. Only four real parameters remain, irrespective of the number of leaves.

We first prove that the rounding satisfies each clause with probability at least~$\tfrac78$ times its SDP value. In Section~\ref{sec:margin} we show that the same estimates give the additional~$\eps_0$ for every clause of length other than three. The numerical work is confined to the proof. The algorithm itself neither enumerates trees nor evaluates multivariate Gaussian probabilities. Section~\ref{sec:bits} explains how to implement it using random bits.

\section{The basic SDP relaxation and the rounding procedure}\label{S-SDP}
For a clause~$C$ let~$V(C)$ be the set of its variables, let $\Omega_C=\{\alpha:V(C)\to\{0,1\}\}$, and let~$\Omega_C^+$ be the set of assignments satisfying~$C$. We put $\alpha(\neg x)=1-\alpha(x)$. The basic relaxation of~\cite{R08,BHPZ26} has a distribution $\mu_C\in\Delta(\Omega_C)$ for each clause and unit vectors~$\bv_0$ and~$\bv_x$ for~$x\in V$. The vector~$\bv_0$ represents~$0$.
\begin{figure}[!t]
\[
\boxed{
\begin{aligned}
\max\quad&
\sum_{C\in\cC}w_C\,\mu_C(\Omega_C^+)
\\[4pt]
\text{s.t.}\quad&
\bv_x\cdot\bv_x \EQ 1 \;,
&&x \IN V\cup\{0\}
\\[2pt]
&\mu_C \IN \Delta(\Omega_C)\;,
&&C \IN \cC
\\[2pt]
&\Pr_{\alpha\sim\mu_C}[\alpha(x)=1]
\EQ\frac{1-\bv_0\cdot\bv_x}{2}\;,
&&x \IN V(C) \;,\; C \IN \cC
\\[5pt]
&\Pr_{\alpha\sim\mu_C}[\alpha(x)\ne\alpha(y)]
\EQ\frac{1-\bv_x\cdot\bv_y}{2}\;,
&&x,y \IN V(C) \;,\; C \IN \cC
\end{aligned}
}
\]
\caption{The basic SDP relaxation of MAX SAT, in the notation of~\cite{BHPZ26}.}\label{F-SDP}
\end{figure}

In Figure~\ref{F-SDP}, local distributions agree on first and second moments through the common Gram matrix. We impose no further consistency conditions on larger intersections. A Boolean assignment~$A$ gives a feasible solution by taking $\bv_x=(-1)^{A(x)}\bv_0$ and concentrating each~$\mu_C$ on the restriction of~$A$. Thus $\OPT(I)\le\SDP(I)$.

The basic relaxation may have exponentially many entries in a local distribution. For the algorithm we retain the distributions only for~$|C|\le25$ and maximize $\sum_{C\in\cC} w_Cr_C$, where
\[
 r_C \EQ \begin{cases}\mu_C(\Omega_C^+)& |C| \LE 25,\\1&|C| \GE 26.\end{cases}
\]
Thus~$1-r_C$ is the probability that the local assignment leaves~$C$ unsatisfied for~$|C|\le25$. Giving full credit to longer clauses and dropping their distributions can only increase the optimum, so the new optimum~$\SDP_{25}(I)$ satisfies~$\SDP_{25}(I)\ge\SDP(I)$.

\subsection{Rounding}\label{sec:rounding}
Draw a single standard Gaussian vector~$\bg$. For each~$x\in V$ put $b_x=\bv_0\cdot\bv_x$. If~$|b_x|<1$, let
\[
 \bv_x^\perp \EQ \frac{\bv_x-b_x\bv_0}{\sqrt{1-b_x^2}},
 \qquad Z_x \EQ \bg\cdot\bv_x^\perp.
\]
If~$|b_x|=1$, use a fresh independent standard normal score~$Z_x$. First set
\[
 \boxed{\quad A(x) \EQ \ind\{Z_x>t(b_x)\},\qquad
 t(b) \EQ \frac{11}{13}\sqrt{\frac2\pi}\,b\exp(3b^2/4).\quad}
\]
Then flip each~$A(x)$ with probability~$1/13$, independently of the scores and the other flips. Figure~\ref{fig:threshold} shows the threshold and its tangent at the origin.

We have some freedom in choosing~$t$. For any differentiable odd threshold, a single example with three literals forces the slope at the origin (Section~\ref{sec:triple}). We chose the exponential threshold above because it is one of the simplest we found. A separate calculation shows that the polynomial~$t_{\rm poly}(b)=\sqrt{2/\pi}\,b(11+8b^2+4b^4)/13$ also gives Theorem~\ref{thm:main}, but the exponential threshold gives stronger bounds for unit clauses in Section~\ref{sec:general}.

Set~$A(\neg x)=1-A(x)$. Since~$t$ is odd, the same rule applies to both signs of~$x$ if we set~$\bv_{\neg x}=-\bv_x$ and~$Z_{\neg x}=-Z_x$ and use the same flip. Ties have probability zero.

\begin{figure}[!t]
\centering
\begingroup
\newcommand{\ThresholdPath}[1]{%
  \ifdefined\pdfliteral\pdfliteral{#1}%
  \else\ifdefined\pdfextension\pdfextension literal {#1}%
  \else\fi\fi}
\setlength{\unitlength}{1pt}
\small
\definecolor{ThresholdInk}{rgb}{0.015,0.25,0.30}
\definecolor{TangentInk}{gray}{0.33}
\begin{picture}(348,177)(-172,-99)
  {\color[gray]{0.84}\linethickness{0.28pt}
   \multiput(-144,-72)(72,0){5}{\line(0,1){144}}
   \multiput(-144,-72)(0,24){7}{\line(1,0){288}}}%
  {\color[gray]{0.53}\linethickness{0.45pt}
   \put(-144,0){\line(1,0){288}}
   \put(0,-72){\line(0,1){144}}}%
  \put(-144,-81){\makebox(0,0){$-1$}}
  \put(-72,-81){\makebox(0,0){$-0.5$}}
  \put(0,-81){\makebox(0,0){$0$}}
  \put(72,-81){\makebox(0,0){$0.5$}}
  \put(144,-81){\makebox(0,0){$1$}}
  \put(0,-94){\makebox(0,0){Bias~$b$}}
  \put(-150,-72){\makebox(0,0)[r]{$-1.5$}}
  \put(-150,-48){\makebox(0,0)[r]{$-1$}}
  \put(-150,-24){\makebox(0,0)[r]{$-0.5$}}
  \put(-150,0){\makebox(0,0)[r]{$0$}}
  \put(-150,24){\makebox(0,0)[r]{$0.5$}}
  \put(-150,48){\makebox(0,0)[r]{$1$}}
  \put(-150,72){\makebox(0,0)[r]{$1.5$}}%
  \put(0,0){\ThresholdPath{%
    q 0.996264 0 0 0.996264 0 0 cm
    q 0.33 G 0.9 w [5.03759 3.02255] 0 d
    -144 -32.40639 m 144 32.40639 l S Q
    0.015 0.25 0.30 RG 1.35 w 1 J 1 j
    -144 -68.60432 m
    -138 -61.45804 -132 -55.50359 -126 -50.35223 c
    -120 -45.20087 -114 -40.8565 -108 -37.06038 c
    -102 -33.26427 -96 -30.01886 -90 -27.14847 c
    -84 -24.27808 -78 -21.78429 -72 -19.54478 c
    -66 -17.30528 -60 -15.32108 -54 -13.50412 c
    -48 -11.68716 -42 -10.03813 -36 -8.4904 c
    -30 -6.94267 -24 -5.49675 -18 -4.09855 c
    -12 -2.70035 -6 -1.35027 0 0 c
    6 1.35027 12 2.70035 18 4.09855 c
    24 5.49675 30 6.94267 36 8.4904 c
    42 10.03813 48 11.68716 54 13.50412 c
    60 15.32108 66 17.30528 72 19.54478 c
    78 21.78429 84 24.27808 90 27.14847 c
    96 30.01886 102 33.26427 108 37.06038 c
    114 40.8565 120 45.20087 126 50.35223 c
    132 55.50359 138 61.45804 144 68.60432 c
    S Q}}%
  \put(150,32.40639){\makebox(0,0)[l]{\color{TangentInk}$t'(0)b$}}
  \put(150,68.60432){\makebox(0,0)[l]{\color{ThresholdInk}$t(b)$}}
\end{picture}
\endgroup
\caption{The threshold~$t(b)$ (solid) and its tangent at zero (dashed). Section~\ref{sec:triple} explains why the slope at zero is forced by a clause of length three.}\label{fig:threshold}
\end{figure}

\begin{theorem}[Local rounding theorem]\label{thm:local}
For every feasible solution of the relaxation defining~$\SDP_{25}(I)$ and every clause~$C$ of length at least two, the above procedure satisfies~$C$ with probability
\[
 P_C \GE \tfrac78 r_C+\eps_0\ind\{|C|\ne 3\}.
\]
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{thm:gap} assuming Theorem~\ref{thm:local}]
Apply the rounding to an optimal solution of the truncated relaxation. By linearity of expectation,
\[
 \OPT(I) \GE \E[\val_I(A)]
 \GE \tfrac78\SDP_{25}(I)+\eps_0 W_{\ne3}(I)
 \GE \tfrac78\SDP(I)+\eps_0 W_{\ne3}(I).
\]
If~$3\notin K$, use $W_{\ne3}(I)=W(I)\ge\SDP(I)$.

If~$3\in K$, take the eight clauses of length three on the same three variables, one for each choice of signs, all of weight one. Every assignment falsifies exactly one of them. Choose~$\bv_0$ and the three variable vectors to be orthonormal. For each clause, assign probability~$\frac14$ to each of the three assignments making exactly one literal true and to the assignment making all three true. The truth values of the literals are unbiased and pairwise independent, so these distributions are feasible for Figure~\ref{F-SDP}. They satisfy their respective clauses with probability one. Thus~$\OPT(I)=7$ and~$\SDP(I)=8$.
\end{proof}

The same expectation bound implies Theorem~\ref{thm:main} in the ideal model. The finite implementation chooses between two assignments. Its guarantee concerns the total weight, since this selection may change individual satisfaction probabilities.

\section{Reduction to trees}\label{sec:trees}
Fix a clause~$C$ of length~$k$. By renaming variables and complementing those that occur negatively in~$C$, we may assume that~$C=x_1\vee\cdots\vee x_k$. Complementing a variable negates its SDP vector and complements its value in every local assignment containing it. Negating its score and keeping the same flip then complements its rounded value by Section~\ref{sec:rounding}. We make this choice separately for each clause.

Write~$\bv_i=\bv_{x_i}$,~$b_i=\bv_0\cdot\bv_i$ and~$Z_i=Z_{x_i}$. For~$k\le25$ identify~$\alpha\sim\mu_C$ with~$S=\{i:\alpha(x_i)=1\}$. Thus~$\mu_C(A)=\Pr[S=A]$. By Figure~\ref{F-SDP}, the singleton and pair marginals satisfy
\[
\begin{aligned}
 p_i&\EQ \Pr_{\alpha\sim\mu_C}[i\in S] \EQ \tfrac12(1-b_i),\\
 p_{ij}&\EQ \Pr_{\alpha\sim\mu_C}[i\in S,\ j\in S]
       \EQ \tfrac14(1-b_i-b_j+\bv_i\cdot\bv_j)\qquad(i \NE j),\\
 1-r_C&\EQ \mu_C(\varnothing).
\end{aligned}
\]
Let~$Q_C=1-P_C$ be the probability that~$C$ is unsatisfied after rounding. For~$k\le25$ we compare~$Q_C$ with~$1-r_C$, the probability that~$C$ is unsatisfied under~$\mu_C$.

Put~$a=1/13$, $q=1-a=12/13$, $m=q-a=11/13$ and~$t_i=t(b_i)$. Given the scores~$\bZ=(Z_1,\ldots,Z_k)$, a variable initially true becomes false with probability~$a$ and one initially false stays false with probability~$q$. Thus
\[
 Q_i(Z_i) \DEQ \Pr[A(x_i)=0\mid\bZ] \EQ a+m\ind\{Z_i\le t_i\}.
\]
Write~$Q_i$ for the random variable~$Q_i(Z_i)$. Given~$\bZ$, the flips are independent, so~$\prod_i Q_i$ is the conditional probability that~$C$ is unsatisfied. Averaging over~$\bZ$ gives~$Q_C$.

We first prove Theorem~\ref{thm:local} with~$\eps_0=0$. In terms of~$Q_C$, our first goal is
\begin{equation}\label{eq:failure}
 Q_C \EQ \E\left[\prod_{i=1}^k Q_i\right] \LE 1-\tfrac78 r_C \EQ \tfrac18+\tfrac78(1-r_C).
\end{equation}
Since~$Q_i\le q$, we have~$Q_C\le q^k$. This proves~\eqref{eq:failure} if~$r_C\le\tfrac87(1-q^k)$, in particular whenever~$k\ge26$ since~$q^{26}<1/8$. For~$2\le k\le25$ we give a reduction here and complete the proof in Section~\ref{sec:basic-bound}.

\subsection{Gaussian comparison}\label{sec:comparison}
How does~$Q_C$ change when two literals become more likely to be true together while their individual probabilities stay fixed? Let~$R$ be the correlation matrix of~$\bZ$. Each score is a standard normal, so~$R_{ii}=1$. The matrix~$R$ is positive semidefinite, but it may be singular. For example, two identical scores give two identical rows.

Put $\sigma_i^2=p_i(1-p_i)$. For $0<p_i,p_j<1$, projecting away the direction~$\bv_0$ and normalizing gives
\[
 R_{ij} \EQ \bv_i^\perp\cdot\bv_j^\perp
       \EQ \frac{p_{ij}-p_i p_j}{\sigma_i\sigma_j}.
\]
Thus increasing~$p_{ij}$ increases~$R_{ij}$ without changing the thresholds. If~$p_i$ is~$0$ or~$1$, Section~\ref{sec:rounding} assigns~$x_i$ an independent score, so~$R_{ij}=0$ for~$j\ne i$.

Write~$Q_C(\bt,R)$ for the expectation in~\eqref{eq:failure} at thresholds~$\bt=(t_1,\ldots,t_k)$ with~$\bZ\sim\N(0,R)$. Let~$\Phi,\phi$ denote the standard normal distribution function and density, and~$\phi_2(x,y;r)$ the bivariate standard normal density with correlation~$r$.

In the next two lemmas the conditional expectation of the product is the probability that all the remaining literals round to false, given the indicated scores. We use the conditional Gaussian distribution of the remaining scores and the independent flips. An empty product is~$1$. Appendix~\ref{app:gaussian} gives the proofs.

\begin{lemma}[Correlation derivative]\label{lem:corr}
Suppose~$R$ is positive definite and~$i\ne j$. Vary~$R_{ij}$ and~$R_{ji}$ together, keeping the other entries and all thresholds fixed. Then
\begin{equation}\label{eq:plackett}
\frac{\partial Q_C}{\partial R_{ij}}
    \EQ m^2\phi_2(t_i,t_j;R_{ij})\,
      \E\left[\prod_{h\ne i,j}Q_h\ \middle|\ Z_i=t_i,Z_j=t_j\right] \GE 0.
\end{equation}
\end{lemma}

\begin{lemma}[Threshold derivative]\label{lem:threshold}
For positive definite~$R$, varying only the threshold~$t_i$ gives
\[
 \frac{\partial Q_C}{\partial t_i}
 \EQ m\phi(t_i)\E\left[\prod_{h\ne i}Q_h\,\middle|\,Z_i=t_i\right].
\]
\end{lemma}

\begin{lemma}[Gaussian comparison]\label{lem:comparison}
Let~$R$ and~$R'$ be correlation matrices, possibly singular. If~$R_{ij}\le R'_{ij}$ for every~$i\ne j$, then for fixed finite thresholds
\[
 Q_C(\bt,R) \LE Q_C(\bt,R').
\]
The inequality is strict if at least one off-diagonal entry increases strictly.
\end{lemma}

We also use the Gaussian sign formula. For jointly Gaussian standard normals~$X,Y$ of correlation~$r$, we have~$\Pr[XY<0]=\arccos(r)/\pi$. Equivalently, a random hyperplane through the origin separates two unit vectors at angle~$\theta$ with probability~$\theta/\pi$. Indeed, take~$X,Y$ to be their inner products with the same standard Gaussian vector, normal to the hyperplane. Then~$r=\cos\theta$. Goemans and Williamson use this fact in their MAX CUT algorithm~\cite[Lemma~3.2]{GW95}. Appendix~\ref{app:gaussian} derives the formula from Plackett's identity.

\subsection{Uncrossing the local distribution}\label{sec:uncrossing}
Fix a clause~$C$ with local distribution~$\mu_C$, and let~$S\subseteq[k]$ be the random set of indices of the true literals. For every~$A\subseteq[k]$, put
\[
 p_A \EQ \Pr_{S\sim\mu_C}[A\subseteq S] \EQ \sum_{B\supseteq A}\mu_C(B).
\]
Thus~$p_A$ is the probability that \emph{all} literals in~$A$ are true, while~$\mu_C(A)$ is the probability that \emph{exactly} the literals in~$A$ are true. In particular,~$p_\varnothing=1$,~$p_i=p_{\{i\}}$ and $p_{ij}=p_{\{i,j\}}$.

The map from the probabilities~$\mu_C(A)$ to the joint probabilities~$p_A$ is the \emph{upper zeta transform} on the Boolean lattice of subsets of~$[k]$. By \emph{M\"obius inversion},
\[
 \mu_C(A) \EQ \sum_{B\supseteq A}(-1)^{|B|-|A|}p_B.
\]
This is inclusion--exclusion. Start with~$A\subseteq S$ and exclude the events~$i\in S$ for~$i\notin A$. Indeed, after substituting the sum for~$p_B$, each~$\mu_C(D)$ with~$D\supseteq A$ has coefficient~$\sum_{A\subseteq B\subseteq D}(-1)^{|B|-|A|}$, which is one if~$D=A$ and zero otherwise.

The singleton and pair marginals~$p_i,p_{ij}$ determine the Gram matrix of~$\bv_0,\ldots,\bv_k$ and hence the thresholds, the correlation matrix~$R$ and the rounding probability~$P_C$. In general, the SDP value~$r_C=1-\mu_C(\varnothing)$ is not determined by these marginals. Taking~$A=\varnothing$ and subtracting from one gives the usual inclusion--exclusion formula for a union,
\[
 r_C \EQ \sum_{\varnothing\ne B\subseteq[k]}(-1)^{|B|+1}p_B.
\]

For~$k=2$ this gives~$r_C=p_1+p_2-p_{12}$. For~$k=3$ with~$p_i=1/2$ and~$p_{ij}=1/4$, put~$w=p_{\{1,2,3\}}$. Inversion gives
\[
 \begin{array}{c|cccc}
  A & \varnothing & \text{each singleton} & \text{each pair} & \{1,2,3\}\\ \hline
  \mu_C(A)&1/4-w&w&1/4-w&w
 \end{array}
 \qquad 0 \LE w \LE 1/4.
\]
For every~$w$ we have~$p_{ij}=p_i p_j$, so the projected unit vectors~$\bv_1^\perp,\bv_2^\perp,\bv_3^\perp$ are mutually orthogonal. Thus the Gaussian scores are independent. The zero thresholds give independent fair bits, and the independent flips preserve this property. Hence~$P_C=7/8$, while~$r_C=3/4+w$ ranges from~$3/4$ to~$1$. The case~$w=1/4$ is the tight example in Section~\ref{sec:triple}.

Fixing $p_i,p_{ij}$ leaves at most $2^k-1-k-\binom{k}{2}$ free parameters in the distribution~$\mu_C$. We can use the~$p_A$ with~$|A|\ge3$, subject to~$\mu_C(A)\ge0$ for all~$A$. The count is exact if some feasible distribution gives every set positive probability. For~$k\ge3$, fixing~$r_C$ adds one independent equation, since each triple probability has coefficient one in the sum above.

\lead{Which correlations do we have to consider?}
Fix~$p_1,\ldots,p_k$ and~$r_C$. This fixes the thresholds and the right-hand side of~\eqref{eq:failure}. We maximize~$Q_C$ over the choices of the~$\binom{k}{2}$ pair marginals realizable together in a local distribution with these prescribed values. We will see that every maximizing distribution has a tree structure.

Why can we compare distributions on~$C$ without considering the other clauses? Every local distribution on~$C$ yields a valid correlation matrix~$R$. To see this, for~$0<p_i<1$ put
\[
 X_i \EQ \frac{\ind\{i\in S\}-p_i}{\sigma_i}.
\]
Here~$X_i$ is the centered truth indicator of~$x_i$ divided by its standard deviation. If~$p_i$ is~$0$ or~$1$, the indicator is constant. In this case take~$X_i$ to be a fresh standard normal independent of~$S$ and of the other such normals. In either case~$\E[X_i^2]=1$ and~$\E[X_iX_j]=R_{ij}$ by Section~\ref{sec:comparison}. Hence~$R$ is positive semidefinite since
\[
 c^\top R c \EQ \E\left[\left(\sum_i c_i X_i\right)^2\right] \GE 0
 \qquad\text{for every }c \IN \R^k.
\]
The variables~$X_i$ need not be Gaussian. Their covariance matrix~$R$ suffices to define the Gaussian vector~$\bZ\sim\N(0,R)$ used in rounding. Thus we may apply Lemma~\ref{lem:comparison} even if the new distribution on~$C$ is incompatible with other clauses. The original SDP solution stays unchanged.

\lead{Uncrossing.}
Two sets~$A,B$ \emph{cross} if they intersect and neither contains the other. Uncrossing moves probability from~$A$ and~$B$ to their intersection and union. More precisely, choose~$0<\tau\le\min\{\mu_C(A),\mu_C(B)\}$. Subtract~$\tau$ from each of~$\mu_C(A)$ and~$\mu_C(B)$ and add~$\tau$ to each of~$\mu_C(A\cap B)$ and~$\mu_C(A\cup B)$.

In the uncrossing of Figure~\ref{fig:uncross} we take~$\tau=1/4$ and make the transfer
\[
 \{1,2\},\ \{2,3\}
 \quad\longrightarrow\quad
 \{2\},\ \{1,2,3\}.
\]
The singleton marginals and~$r_C$ stay fixed, even though~$\mu_C(\{2\})$ increases by~$\tau$. The only pair probability to change is~$p_{13}$, which increases by~$\tau$. Thus only~$R_{13}$ and~$R_{31}$ increase, and Lemma~\ref{lem:comparison} gives a strict increase in~$Q_C$. For~$k\ge3$, if every set initially has positive probability, we can relabel and reverse this move to vary any one pair marginal by a small amount while keeping the others fixed.

\begin{lemma}[Uncrossing]\label{lem:tree}
Fix the singleton marginals and~$r_C$. In any local distribution maximizing~$Q_C$, the nonempty sets of positive probability form a \emph{laminar family}. Any two such sets are disjoint or one contains the other.
\end{lemma}
\begin{proof}
The feasible set is compact. With the~$p_i$ fixed,~$R$ varies continuously with the pair marginals, and~$Q_C$ is continuous even at singular matrices (Appendix~\ref{app:gaussian}). Hence a maximum exists whenever the data are feasible.

Suppose two crossing sets~$A,B$ have positive probability in a maximizing distribution. Uncross them with~$\tau=\min\{\mu_C(A),\mu_C(B)\}$. This preserves the singleton marginals since $\ind_A+\ind_B=\ind_{A\cap B}+\ind_{A\cup B}$. As~$A\cap B\ne\varnothing$, the probability of the empty set also stays fixed, and hence so does~$r_C$.

For~$i\in A\setminus B$ and~$j\in B\setminus A$,~$p_{ij}$ increases by~$\tau$. All other pair marginals stay fixed. Such a pair exists and $0<p_i,p_j<1$, so at least one correlation increases and none decreases. Lemma~\ref{lem:comparison} gives a strict increase in~$Q_C$, a contradiction.
\end{proof}

\begin{samepage}
\lead{Reading probabilities from a tree.}
We call~$\mu_C$ \emph{laminar} if the nonempty sets~$A$ with $\mu_C(A)>0$ form a laminar family. To draw the tree, include the full set and every singleton even if their probabilities are zero. The full set is the root. The parent of each other node is its smallest strict superset. The singletons are the leaves. The empty set stays outside the tree.\par

For a node~$A$, the nodes containing~$A$ form the path from the root to~$A$. Thus~$p_A$ is the sum of the probabilities~$\mu_C(B)$ over the nodes~$B$ on this path, including both endpoints. At leaf~$i$ this gives~$p_i$. The paths to~$i$ and~$j$ coincide down to their lowest common ancestor~$A(i,j)$, so $p_{ij}=p_{A(i,j)}$. Conversely, if~$B$ is the parent of~$A$, then $\mu_C(A)=p_A-p_B$. At the root, $\mu_C([k])=p_{[k]}$.\par
\end{samepage}

\begin{figure}[!t]
\centering
\begin{minipage}[c]{0.42\linewidth}
\centering
\begin{tabular}{ccc}
\toprule
$S$ & Before & After\\
\midrule
$\varnothing$ & $1/4$ & $1/4$\\
$\{1,2\}$     & $1/2$ & $1/4$\\
$\{2,3\}$     & $1/4$ & $0$\\
$\{2\}$       & $0$   & $1/4$\\
$\{1,2,3\}$   & $0$   & $1/4$\\
\bottomrule
\end{tabular}
\end{minipage}\hspace{0.03\linewidth}%
\begin{minipage}[c]{0.50\linewidth}
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(210,115)
\put(106,107){\makebox(0,0){$\{1,2,3\}$}}
\put(106,94){\makebox(0,0){$(1/4,1/4)$}}
\qbezier(98,86)(82,76)(66,66)
\qbezier(114,86)(143,56)(172,26)
\put(58,59){\makebox(0,0){$\{1,2\}$}}
\put(58,46){\makebox(0,0){$(1/4,1/2)$}}
\qbezier(53,38)(41,32)(29,26)
\qbezier(63,38)(75,32)(87,26)
\put(22,19){\makebox(0,0){$\{1\}$}}
\put(22,6){\makebox(0,0){$(0,1/2)$}}
\put(94,19){\makebox(0,0){$\{2\}$}}
\put(94,6){\makebox(0,0){$(1/4,3/4)$}}
\put(179,19){\makebox(0,0){$\{3\}$}}
\put(179,6){\makebox(0,0){$(0,1/4)$}}
\end{picture}
\end{minipage}
\caption{Uncrossing with~$\tau=1/4$. The tree represents the last column. Each node~$A$ shows~$(\mu_C(A),p_A)$. At leaf~$2$ we have $\mu_C(\{2\})=1/4$, while $p_2=1/4+1/4+1/4=3/4$. The common part of the paths to~$1$ and~$2$ gives $p_{12}=1/2$.}\label{fig:uncross}
\end{figure}

\begin{lemma}[Uniqueness of a laminar distribution]\label{lem:laminar-unique}
A laminar distribution is uniquely determined by its singleton and pair marginals, even if the tree is unknown.
\end{lemma}
\begin{proof}
For~$|A|\ge2$, let~$D$ be the smallest node containing~$A$. Every set of positive probability that contains~$A$ also contains~$D$, so~$p_A=p_D$. By minimality,~$A$ meets two different children of~$D$. Choosing~$i,j\in A$ in different children gives $p_{ij}=p_D$. Since $p_A\le p_{ij}$ for every pair in~$A$, we obtain
\[
 p_A \EQ \min_{i,j\in A,\,i<j}p_{ij}.
\]
Thus all the~$p_A$ are determined. M\"obius inversion now recovers~$\mu_C$.
\end{proof}

\lead{How many parameters remain?}
Fix the~$p_i$,~$r_C$ and a tree with labeled leaves. Only the~$p_A$ at internal nodes remain to be chosen. Write~$d_A+1$ for the number of children of~$A$. Summing~$\mu_C(A)$ over all nodes gives
\begin{equation}\label{eq:tree-normalization}
        \sum_i p_i-\sum_{A\ {\rm internal}}d_A p_A \EQ r_C .
\end{equation}
Each internal~$p_A$ occurs once positively and once negatively per child. Conversely, nonnegative values of~$p_A$ satisfying this equation and nondecreasing along every root-to-leaf path give a distribution by taking differences as above and assigning probability~$1-r_C$ to the empty set.

Each internal node has at least two children. Counting edges gives $\sum_{A\ {\rm internal}}d_A=k-1$, so there are at most~$k-1$ internal nodes. Equation~\eqref{eq:tree-normalization} removes one parameter. Thus each labeled tree needs at most~$k-2$ real parameters to determine all~$\binom{k}{2}$ pair marginals. For~$k=5$ this reduces ten entries to at most three parameters.

\subsection{Induction by deleting a literal}\label{sec:deletion}
We set up an induction on~$k$ to prove the \emph{ordinary bound}
\[
 Q_C \LE 1-\tfrac78 r_C \EQ \tfrac18+\tfrac78(1-r_C)
\]
for every local distribution~$\mu_C$ on every clause~$C$ of length~$2\le k\le25$. The induction also needs auxiliary bounds for shorter clauses. Here we prove the deletion step and Proposition~\ref{prop:reduction}, which describes a shortest counterexample if one exists.

\lead{Deleting a literal.}
For~$x_i\in C$ form~$C'=C\setminus\{x_i\}$. We use~$C'$ only in the proof. The input stays unchanged. Draw~$S$ from~$\mu_C$ and put~$S'=S\setminus\{i\}$. We simply forget the truth value of~$x_i$. Thus for each set~$T$ of remaining indices,
\[
 \mu_{C'}(T) \EQ \mu_C(T)+\mu_C(T\cup\{i\}).
\]
All remaining singleton and pair marginals are unchanged. The assignment satisfies~$C$ and leaves~$C'$ unsatisfied exactly when~$x_i$ is the only true literal. Taking~$T=\varnothing$ gives
\[
 r_{C'} \EQ r_C-\mu_C(\{i\}).
\]
We call~$\mu_C(\{i\})$ the \emph{singleton probability} of~$i$. For example, in the last column of Figure~\ref{fig:uncross},~$r_C=3/4$. Whenever~$x_1$ is true, so is~$x_2$. Thus deleting~$x_1$ leaves~$r_{C'}=3/4$, even though~$p_1=1/2$. Deleting~$x_2$ gives~$r_{C'}=1/2$, since~$\mu_C(\{2\})=1/4$.
For a laminar distribution,~$\mu_C(\{1\})=p_1-\max_{i\ne1}p_{1i}$. Indeed, the nonsingletons of positive probability containing~$1$ form a chain. If there are any, choose~$i\ne1$ in the smallest of them. The pair~$\{1,i\}$ then occurs in all of them. This is the loss obtained by choosing the best neighbor in Deng's pruning inequality~\cite[Section~3.1, (17)]{Deng26}.

\lead{What happens under rounding?}
Suppose we delete~$x_1$, relabeling if necessary. Condition on the Gaussian score vector~$\bZ$ and all flips except that of~$x_1$. Whether~$C'$ is satisfied is now determined. If~$C'$ is unsatisfied, then~$C$ is unsatisfied precisely when~$x_1$ is false after its flip. The conditional probability of this is either~$1/13$ or~$12/13$, hence at most~$q$. Averaging gives
\[
                       Q_C \LE q\,Q_{C'}.
\]

\lead{Why prove auxiliary bounds?}
Applying the ordinary bound to~$C'$ gives
\[
 Q_C \LE q\bigl(\tfrac18+\tfrac78(1-r_C+\mu_C(\{1\}))\bigr).
\]
The factor~$q$ compensates for a small increase in~$1-r_C$. To allow larger increases, we prove bounds of the form
\begin{equation}\label{eq:shift}
 Q_C \LE \frac{1}{8q^\ell}+\frac78(1-r_C-\eta_{k,\ell})^+,
\end{equation}
where~$x^+=\max\{x,0\}$. The nonnegative integer~$\ell$ is the \emph{level} of the bound. Each pair~$(k,\ell)$ has one nonnegative real threshold~$\eta_{k,\ell}$. At level zero we set~$\eta_{k,0}=0$, giving the ordinary bound.

Write~$B_\ell=1/(8q^\ell)$. The bound stays at~$B_\ell$ while~$1-r_C\le\eta_{k,\ell}$. When deleting a literal we can either stay at the same level or go up one level, since~$qB_{\ell+1}=B_\ell$. Starting from the ordinary bound, the level counts how many factors of~$q$ we have used to increase the constant term.

\lead{The induction statement.}
We call~\eqref{eq:shift} for a given pair~$(k,\ell)$ a \emph{row}. The induction statement at length~$k$ is that the ordinary row~$(k,0)$ and each auxiliary row listed for~$k$ in Table~\ref{tab:induction} hold for \emph{every} local distribution.

Section~\ref{sec:pairs} proves the two rows~$(2,0)$ and~$(2,3)$ directly. At length~$k\ge3$ we assume all rows at length~$k-1$, with no restriction on the singleton probabilities.

\lead{The two cases.}
Fix a row~$(k,\ell)$ with~$k\ge3$. Write~$\eta=\eta_{k,\ell}$ and let~$s=s_{k,\ell}$ be its deletion cutoff, defined below. Choose~$i$ minimizing~$\mu_C(\{i\})$ among all literals, breaking ties arbitrarily. This minimizes the loss in~$r_C$.

If~$\mu_C(\{i\})\le s$, delete~$x_i$ and apply the shorter row~$(k-1,\ell')$ to~$C'$. Lemma~\ref{lem:delete} gives~\eqref{eq:shift}.

Otherwise every singleton has probability greater than~$s$. For~$3\le k\le5$ we use this in the tree analysis of Sections~\ref{sec:short} and~\ref{sec:short-check}, and for~$6\le k\le25$ in the Gaussian estimates of Sections~\ref{sec:long} and~\ref{sec:cut-check}. Section~\ref{sec:basic-bound} completes the induction.

\begin{table}[!t]
\centering
\setlength{\tabcolsep}{11pt}
\begin{tabular}{ccccc}
\toprule
\multicolumn{3}{c}{Bound to prove} & \multicolumn{2}{c}{Deletion step}\\
\cmidrule(lr){1-3}\cmidrule(lr){4-5}
$k$ & $\ell$ & $\eta_{k,\ell}$ & $s_{k,\ell}$ & After deletion\\
\midrule
2&3&$753/16384$&---&---\\
3&2&$47/1024$&$1/16384$&$(2,3)$\\
4&1&$9/256$&$11/1024$&$(3,2)$\\
4&2&$15/256$&$1/1024$&$(3,2)$\\
5&1&$12/256$&$3/256$&$(4,2)$\\
6&1&$6/256$&$37/1024$&$(5,1)$\\
\bottomrule
\end{tabular}
\caption{The six auxiliary bounds and the corresponding deletion steps.}
\label{tab:induction}
\end{table}

\lead{Deriving the cutoff from the thresholds.}
Take~$\ell'=\ell+1$ if~$(k-1,\ell+1)$ occurs in Table~\ref{tab:induction}, and~$\ell'=\ell$ otherwise. In either case we have a row~$(k-1,\ell')$. Write~$\eta'=\eta_{k-1,\ell'}$ and set
\[
 s_{k,\ell} \EQ \begin{cases}
   \eta'-\eta&\text{if }\ell' \EQ \ell+1,\\[2pt]
   \eta'-\eta+\dfrac{12+\ell}{1024}&\text{if }\ell' \EQ \ell .
 \end{cases}
\]
If~$\ell'=\ell+1$, then~$qB_{\ell'}=B_\ell$, so the change in threshold must cover the increase in the probability of the empty set. If~$\ell'=\ell$, the saving~$B_\ell-qB_\ell$ allows an additional increase of~$(12+\ell)/1024$.

For the ordinary rows we get~$s_{5,0}=9/256$,~$s_{6,0}=12/256$ and~$s_{7,0}=6/256$. These are the three steps from level zero to level one. At all other lengths~$3\le k\le25$ we use~$\ell'=0$ and~$s_{k,0}=3/256$.

\lead{Example.}
Starting with the ordinary bound for five literals, we use the successive bounds
\[
 (5,0)\ \longrightarrow\ (4,1)\ \longrightarrow\ (3,2)\ \longrightarrow\ (2,3).
\]
The three cutoffs are~$9/256$,~$47/1024-9/256=11/1024$ and~$753/16384-47/1024=1/16384$. Along this chain each threshold is the sum of the preceding cutoffs. The step~$(4,2)\to(3,2)$ stays at level two, so
\[
 s_{4,2} \EQ \frac{47}{1024}-\frac{15}{256}+\frac{14}{1024} \EQ \frac{1}{1024}.
\]

\begin{lemma}[Deletion]\label{lem:delete}
Assume all rows at length~$k-1$. Fix a row~$(k,\ell)$ with~$k\ge3$. If~$\min_i\mu_C(\{i\})\le s_{k,\ell}$, then~\eqref{eq:shift} holds.
\end{lemma}
\begin{proof}
Delete a literal attaining the minimum. Then~$1-r_{C'}\le1-r_C+s$, so
\[
 (1-r_{C'}-\eta')^+ \LE (1-r_C-\eta)^++(s+\eta-\eta')^+.
\]
Using~$Q_C\le qQ_{C'}$ and the induction hypothesis, it suffices to prove
\[
 q\bigl(B_{\ell'}+\tfrac78(s+\eta-\eta')^+\bigr) \LE B_\ell.
\]
If~$\ell'=\ell+1$, the positive part vanishes and~$qB_{\ell+1}=B_\ell$. If~$\ell'=\ell$, Bernoulli's inequality gives~$q^{-\ell}=(1+1/12)^\ell\ge1+\ell/12$, so~$q^\ell(12+\ell)\le12$. Multiplying the left side by~$q^\ell$ gives at most
\[
 q\left(\tfrac18+\tfrac78\cdot\tfrac{12}{1024}\right)
    \EQ \tfrac18-\tfrac1{6656} \LT \tfrac18.\qedhere
\]
\end{proof}

\lead{Choosing the thresholds.}
For fixed~$\eta$ a larger~$\eta'$ allows a larger cutoff at length~$k$ but makes the bound at length~$k-1$ more demanding. We chose fractions with power-of-two denominators to balance these requirements. We made no attempt to optimize them.

\lead{The conclusion of the reduction.}
For each row define the slack in~\eqref{eq:shift} by
\[
 D_{k,\ell}(\mu_C) \EQ B_\ell+\tfrac78(1-r_C-\eta_{k,\ell})^+-Q_C.
\]
Thus~$D_{k,0}(\mu_C)=P_C-\tfrac78 r_C$. A counterexample to a row is a distribution with~$D_{k,\ell}<0$.

\begin{proposition}[Reduction to a shortest counterexample]\label{prop:reduction}
Suppose some row fails. Let~$k$ be the smallest length at which this happens and fix a failing row~$(k,\ell)$. Either~$k=2$, or~$D_{k,\ell}$ has a negative minimum over all local distributions satisfying
\[
 1-r_C \GE \eta_{k,\ell},\qquad
 \mu_C(\{i\}) \GE s_{k,\ell}\quad(1 \LE i \LE k).
\]
Every minimizer is laminar and all the singleton inequalities are strict.
\end{proposition}
\begin{proof}
Suppose~$k\ge3$ and write~$\eta=\eta_{k,\ell}$ and~$s=s_{k,\ell}$. By minimality of~$k$, every row at length~$k-1$ holds. Lemma~\ref{lem:delete} therefore gives~$\mu_C(\{i\})>s$ for every~$i$ in any counterexample to this row.

We next arrange that~$1-r_C\ge\eta$. For the ordinary row this is automatic since~$\eta_{k,0}=0$. If~$1-r_C<\eta$, choose distinct~$v,w$. Subtract~$\tau$ from each of~$\mu_C(\{v\})$ and~$\mu_C(\{w\})$ and add~$\tau$ to each of~$\mu_C(\varnothing)$ and~$\mu_C(\{v,w\})$. All~$p_i$ stay fixed, and the only pair probability to change is~$p_{vw}$, which increases by~$\tau$. By Lemma~\ref{lem:comparison},~$Q_C$ cannot decrease. The right-hand side of~\eqref{eq:shift} stays at~$B_\ell$ until~$1-r_C$ reaches~$\eta$. Neither singleton probability can reach~$s$ first, since this would contradict Lemma~\ref{lem:delete}. We thus obtain a counterexample in the stated domain.

This domain is compact. Since~$s\le p_i\le1-\eta-(k-1)s$, all the marginals lie strictly between zero and one. Hence~$D_{k,\ell}$ is continuous and attains a negative minimum. At any minimizer the singleton inequalities are strict by the first paragraph. Uncrossing two crossing sets of positive probability would preserve~$r_C$, never decrease a singleton probability and strictly increase~$Q_C$, as in Lemma~\ref{lem:tree}. This contradicts minimality.
\end{proof}

\section{Clauses of length at most five}\label{sec:short}
Section~\ref{sec:pairs} handles pairs directly. For~$3\le k\le5$, Proposition~\ref{prop:reduction} leaves only a few tree shapes, but each represents infinitely many distributions. Here we derive necessary conditions at a negative minimum of~$D_{k,\ell}$. Section~\ref{sec:short-check} uses them to exclude whole regions of parameters. Section~\ref{sec:triple} handles a neighborhood of the tight three-literal example analytically.

\subsection{Necessary conditions at a minimum}\label{sec:transfers}
Fix a row~$(k,\ell)$ and a minimizing distribution as in Proposition~\ref{prop:reduction}. Write~$s=s_{k,\ell}$ and~$\eta=\eta_{k,\ell}$. Since~$1-r_C\ge\eta$, we can drop the positive part and write
\[
 D_{k,\ell}(\mu_C) \EQ B_\ell+\tfrac78(1-r_C-\eta_{k,\ell})-Q_C.
\]
In Section~\ref{sec:uncrossing} we fixed the marginals~$p_i$ and~$r_C$ while uncrossing. Here we may vary these quantities when testing whether we have a minimum.

\lead{Enumerating the trees.}
Contract each proper internal node~$A$ with $\mu_C(A)=0$. By symmetry we may ignore leaf labels and the order of the children. Start with the one-leaf tree. For~$k\ge2$, attach to a new root any multiset of at least two smaller trees with~$k$ leaves in total. Removing the root recovers this multiset, so each shape occurs once. Figure~\ref{fig:short-shapes} shows the~$2$,~$5$ and~$12$ shapes for~$k=3,4,5$, respectively.

\begin{figure}[!t]
\centering
\setlength{\unitlength}{1pt}
\newcommand{\TreeEdge}[2]{%
  \edef\TreeMidX{\the\dimexpr(\TreeX pt+#1pt)/2\relax}%
  \edef\TreeMidY{\the\dimexpr(\TreeY pt+#2pt)/2\relax}%
  \qbezier(\TreeX,\TreeY)(\TreeMidX,\TreeMidY)(#1,#2)}
\newcommand{\TreeNode}[3]{%
  \begingroup\def\TreeX{#1}\def\TreeY{#2}#3%
  \put(#1,#2){\circle*{5}}\endgroup}
\newcommand{\Fork}[3]{\TreeEdge{#1}{#2}\TreeNode{#1}{#2}{#3}}
\newcommand{\Leaf}[1]{%
  \TreeEdge{#1}{0}\put(#1,0){\circle*{5}}\put(#1,0){{\color{white}\circle*{3.5}}}}
\newcommand{\TreeAt}[5]{%
  \put(#1,#2){\begin{picture}(0,0)
    \TreeNode{0}{#4}{#5}%
    \put(0,-12){\makebox(0,0){$T_{#3}$}}
  \end{picture}}}
\begin{picture}(464,246)
\small
\put(57,240){\makebox(0,0){\textbf{Three leaves}}}
\put(297,240){\makebox(0,0){\textbf{Four leaves}}}
\put(232,154){\makebox(0,0){\textbf{Five leaves}}}
\linethickness{0.4pt}
\put(2,232){\line(1,0){110}}
\put(132,232){\line(1,0){330}}
\put(2,146){\line(1,0){460}}
\linethickness{0.65pt}
\TreeAt{28}{182}{3,1}{40}{\Leaf{-16}\Fork{8}{20}{\Leaf{0}\Leaf{16}}}
\TreeAt{86}{182}{3,2}{40}{\Leaf{-16}\Leaf{0}\Leaf{16}}
\TreeAt{163}{182}{4,1}{40}{\Leaf{-21}\Fork{7}{27}{\Leaf{-7}\Fork{14}{14}{\Leaf{7}\Leaf{21}}}}
\TreeAt{230}{182}{4,2}{40}{\Leaf{-21}\Fork{7}{20}{\Leaf{-7}\Leaf{7}\Leaf{21}}}
\TreeAt{297}{182}{4,3}{40}{\Fork{-14}{20}{\Leaf{-21}\Leaf{-7}}\Fork{14}{20}{\Leaf{7}\Leaf{21}}}
\TreeAt{364}{182}{4,4}{40}{\Leaf{-21}\Leaf{-7}\Fork{14}{20}{\Leaf{7}\Leaf{21}}}
\TreeAt{431}{182}{4,5}{40}{\Leaf{-21}\Leaf{-7}\Leaf{7}\Leaf{21}}
\TreeAt{37}{89}{5,1}{46}{\Leaf{-26}\Fork{6.5}{36}{\Leaf{-13}\Fork{13}{24}{\Leaf{0}\Fork{19.5}{12}{\Leaf{13}\Leaf{26}}}}}
\TreeAt{115}{89}{5,2}{46}{\Leaf{-26}\Fork{6.5}{32}{\Leaf{-13}\Fork{13}{16}{\Leaf{0}\Leaf{13}\Leaf{26}}}}
\TreeAt{193}{89}{5,3}{46}{\Leaf{-26}\Fork{6.5}{32}{\Fork{-6.5}{16}{\Leaf{-13}\Leaf{0}}\Fork{19.5}{16}{\Leaf{13}\Leaf{26}}}}
\TreeAt{271}{89}{5,4}{46}{\Leaf{-26}\Fork{6.5}{32}{\Leaf{-13}\Leaf{0}\Fork{19.5}{16}{\Leaf{13}\Leaf{26}}}}
\TreeAt{349}{89}{5,5}{46}{\Leaf{-26}\Fork{6.5}{24}{\Leaf{-13}\Leaf{0}\Leaf{13}\Leaf{26}}}
\TreeAt{427}{89}{5,6}{46}{\Fork{-19.5}{24}{\Leaf{-26}\Leaf{-13}}\Fork{13}{32}{\Leaf{0}\Fork{19.5}{16}{\Leaf{13}\Leaf{26}}}}
\TreeAt{37}{18}{5,7}{46}{\Fork{-19.5}{24}{\Leaf{-26}\Leaf{-13}}\Fork{13}{24}{\Leaf{0}\Leaf{13}\Leaf{26}}}
\TreeAt{115}{18}{5,8}{46}{\Leaf{-26}\Leaf{-13}\Fork{13}{32}{\Leaf{0}\Fork{19.5}{16}{\Leaf{13}\Leaf{26}}}}
\TreeAt{193}{18}{5,9}{46}{\Leaf{-26}\Leaf{-13}\Fork{13}{24}{\Leaf{0}\Leaf{13}\Leaf{26}}}
\TreeAt{271}{18}{5,10}{46}{\Leaf{-26}\Fork{-6.5}{24}{\Leaf{-13}\Leaf{0}}\Fork{19.5}{24}{\Leaf{13}\Leaf{26}}}
\TreeAt{349}{18}{5,11}{46}{\Leaf{-26}\Leaf{-13}\Leaf{0}\Fork{19.5}{24}{\Leaf{13}\Leaf{26}}}
\TreeAt{427}{18}{5,12}{46}{\Leaf{-26}\Leaf{-13}\Leaf{0}\Leaf{13}\Leaf{26}}
\end{picture}
\caption{All 19 unordered rooted trees with three to five leaves and no unary nodes. Open circles mark leaves and filled circles mark internal nodes. The root is at the top.}\label{fig:short-shapes}
\end{figure}

For example, fix~$p_1,\ldots,p_5$ and~$r_C$. In~$T_{5,1}$ the four internal probabilities satisfy~\eqref{eq:tree-normalization}, leaving at most three free parameters in the distribution~$\mu_C$. In the star~$T_{5,12}$ the same equation determines every pair probability, since~$p_{ij}=(\sum_{h=1}^5 p_h-r_C)/4$ for all~$i\ne j$.

\subsubsection*{Derivatives with respect to the marginals}
We take the \emph{bias} of a literal to be its probability of being false minus its probability of being true. The bias of~$x_i$ under~$\mu_C$ is~$b_i=1-2p_i$. Its bias after rounding, including the flip, is
\[
 f(b_i) \EQ 2\Pr[A(x_i)=0]-1 \EQ 2\E[Q_i]-1 \EQ m(2\Phi(t(b_i))-1).
\]

For now assume~$R$ is positive definite. Differentiate~$Q_C(\bt,R)$ with respect to one singleton or pair marginal at a time, keeping all the others fixed. Varying~$p_{ij}$ changes only~$R_{ij}$, at rate~$1/(\sigma_i\sigma_j)$. Thus Lemma~\ref{lem:corr} gives
\[
 W_{ij} \DEQ \frac{\partial Q_C}{\partial p_{ij}}
 \EQ \frac{1}{\sigma_i\sigma_j}\frac{\partial Q_C}{\partial R_{ij}}
 \EQ \frac{m^2\phi_2(t_i,t_j;R_{ij})}{\sigma_i\sigma_j}
   \E\left[\prod_{h\ne i,j}Q_h\ \middle|\ Z_i=t_i,Z_j=t_j\right].
\]

Varying~$p_i$ changes both~$t_i=t(1-2p_i)$ and every correlation~$R_{ij}$ with~$j\ne i$, even though the pair marginals stay fixed. The chain rule gives
\[
 g_i \DEQ -\frac{\partial Q_C}{\partial p_i}
 \EQ 2t'(b_i)\frac{\partial Q_C}{\partial t_i}
  -\sum_{j\ne i}\frac{\partial Q_C}{\partial R_{ij}}\frac{\partial R_{ij}}{\partial p_i}.
\]
For the first term use Lemma~\ref{lem:threshold} and~$f'(b)=2m\phi(t(b))t'(b)$. For the sum, differentiate~$\sigma_i\sigma_jR_{ij}=p_{ij}-p_i p_j$. Since~$\partial_{p_i}\sigma_i=(\tfrac12-p_i)/\sigma_i$, we get
\[
 -\sigma_i\sigma_j\frac{\partial R_{ij}}{\partial p_i}
   \EQ p_j+(\tfrac12-p_i)R_{ij}\frac{\sigma_j}{\sigma_i}.
\]
Substituting and using~$\partial_{R_{ij}}Q_C=\sigma_i\sigma_j W_{ij}$ gives
\[
 g_i \EQ f'(b_i)\E\left[\prod_{h\ne i}Q_h\ \middle|\ Z_i=t_i\right]
        +\sum_{j\ne i}W_{ij}\left(p_j+(\tfrac12-p_i)R_{ij}\frac{\sigma_j}{\sigma_i}\right).
\]
The coefficient of~$W_{ij}$ is the average of~$\Pr[j\in S\mid i\in S]$ and~$\Pr[j\in S\mid i\notin S]$, so it lies in~$[0,1]$.

\subsubsection*{Three transfers of probability}
We chose the minimum over \emph{all} distributions satisfying the bounds on the empty set and the singletons. Thus a change in~$\mu_C$ that respects these bounds cannot decrease~$D_{k,\ell}$, even if it destroys laminarity. Since~$\mu_C(\{i\})>s$ for every~$i$, the following transfers are feasible for small~$\tau>0$.

\lead{Between singletons.}
Move probability~$\tau$ from~$\{i\}$ to~$\{j\}$. This decreases~$p_i$ and increases~$p_j$ by~$\tau$, leaving~$r_C$ and all pair probabilities fixed. The derivative of~$D_{k,\ell}$ in this direction is~$g_j-g_i$. The reverse transfer is also possible, so~$g_i=g_j$. Write~$\lambda$ for the common value of~$g_1,\ldots,g_k$.

\lead{To the empty set.}
Move probability~$\tau$ from~$\{i\}$ to~$\varnothing$. The derivative is~$7/8-\lambda$, so~$\lambda\le7/8$. If~$1-r_C>\eta$ we may reverse this transfer, giving equality.

\lead{To a larger set.}
Fix any~$A$ with~$|A|\ge2$. Take~$\tau/|A|$ from each singleton~$\{i\}$ with~$i\in A$ and give~$\tau$ to~$A$. For~$i\in A$ the marginal~$p_i$ increases by~$(1-1/|A|)\tau$. For~$i,j\in A$ with~$i<j$, the pair marginal~$p_{ij}$ increases by~$\tau$. The remaining singleton and pair marginals and~$r_C$ stay fixed. Thus
\[
 \left.\frac{dD_{k,\ell}}{d\tau}\right|_{\tau=0^+}
  \EQ (|A|-1)\lambda - W(A),\qquad
 W(A) \EQ \sum_{\substack{i<j\\i,j\in A}} W_{ij}.
\]
This derivative is nonnegative. It vanishes if~$\mu_C(A)>0$, since then the reverse transfer is possible. As~$W_{ij}\ge0$, taking~$|A|=2$ gives~$\lambda\ge0$. We have proved
\begin{equation}\label{eq:transfer}
\begin{gathered}
 0 \LE g_1 \EQ \cdots \EQ g_k \EQ \lambda \LE \tfrac78,
 \qquad \lambda \EQ \tfrac78\quad\text{if }r_C \LT 1-\eta,\\
 W(A) \LE (|A|-1)\lambda\quad\text{with equality if }\mu_C(A) \GT 0.
\end{gathered}
\end{equation}
Taking pairs gives~$W_{ij}\le\lambda$. Subtract the bound for~$A\setminus\{i\}$ from equality at a parent~$A$ of~$i$ with~$\mu_C(A)>0$ to get $\sum_{j\ne i}W_{ij}\ge\lambda$. Subtract the equalities for all children of a node~$A$ from \eqref{eq:transfer} there. The sum over pairs with lowest common ancestor~$A$ is at most~$d_A\lambda$, with equality except possibly at a root with~$\mu_C(A)=0$. A singleton contributes zero.

\subsubsection*{Derivatives at a singular matrix}
Every singleton has positive probability. The corresponding unit coordinate vectors span the affine hyperplane~$\sum_i x_i=1$. Any other point of~$\{0,1\}^k$ lies off this hyperplane and would give full affine span. Thus singularity occurs precisely when~$S$ is always a singleton. In that case the only linear relation among the scores, up to scaling, is~$\sum_i\sigma_i Z_i=0$.

In fact~$\sum_i\sigma_i t_i>0$. If all~$p_i\le1/2$, all thresholds are nonnegative and at least one is positive. If~$p_i>1/2$, then~$p_j<1-p_i$ for~$j\ne i$ since~$k\ge3$. Hence~$t_j>-t_i$ by oddness and strict monotonicity of~$t$. The triangle inequality in~$L^2$ applied to the relation among the scores gives~$\sum_{j\ne i}\sigma_j\ge\sigma_i$, proving the claim.

Conditioning one or two scores to equal their thresholds leaves the remaining scores supported on the affine hyperplane
\[
 \sum_{i\ \mathrm{remaining}}\sigma_i(Z_i-t_i)
   \EQ -\sum_{i=1}^k\sigma_i t_i \LT 0 .
\]
This is their full conditional support, since every proper principal submatrix of~$R$ is positive definite. No remaining coordinate equals its threshold with positive probability, even if only one coordinate remains.

To justify the transfers, replace~$R$ along each segment by~$(1-\delta)R+\delta I$ with~$\delta>0$. Integrate the chain rule along the segment and let~$\delta$ tend to zero. The one- and two-coordinate conditioning matrices stay nonsingular. The conditional expectations therefore converge continuously by the preceding observation. The limiting integrand is continuous, so its value at the endpoint gives the required one-sided derivative. This argument also covers segments consisting entirely of singular matrices.

\subsection{The tight three-literal distribution}\label{sec:triple}
In the local distribution used in the proof of Theorem~\ref{thm:gap},~$p_i=1/2$ and~$p_{ij}=1/4$. The projected vectors~$\bv_i^\perp$ are orthogonal, so the scores are independent. All thresholds vanish, and the independent flips preserve the fair independent bits. Thus~$P_C=7/8$. Perturbing this distribution determines~$t'(0)$.

Consider the three-leaf star~$T_{3,2}$ in Figure~\ref{fig:short-shapes} with~$r_C=1$. Only the three singletons and the full set can have positive probability. The constraints give
\[
       R_{ij} \EQ \frac{-b_h-b_i b_j}{\sqrt{(1-b_i^2)(1-b_j^2)}},
       \qquad \{i,j,h\} \EQ \{1,2,3\}.
\]
Take~$b=(x,0,0)$. For either sign of~$x$ near zero, assign probability~$(1-x)/4$ to each of~$\{1\}$ and the full set, and~$(1+x)/4$ to each of the other two singletons. The first score is independent of the other two, which have correlation~$-x$. The first literal rounds to false with probability~$(1+f(x))/2$. Applying the Gaussian sign formula to the other two gives
\[
              8Q_C \EQ (1+f(x))(1-L\arcsin x),\qquad L \EQ 2m^2/\pi.
\]
Since~$8Q_C\le1$ is required on both sides of zero, with equality at zero, its derivative~$f'(0)-L$ must vanish there. For any differentiable odd threshold,~$f'(0)=m\sqrt{2/\pi}\,t'(0)$, so we must have~$t'(0)=m\sqrt{2/\pi}$. Our threshold has this slope, as illustrated in Figure~\ref{fig:threshold}.

\lead{Comparison with MAX 2-SAT.}
The rule of Lewin, Livnat and Zwick~\cite{LLZ02} and the optimized rule studied in~\cite{BHZ24} use the same projected Gaussian scores without flips. In our notation their thresholds are
\[
  2\tan(c\arcsin b),\qquad
  \Phi^{-1}\left(\frac{1+\gamma b}{2}\right),
  \qquad c \APX 0.588315,\quad\gamma \APX 0.940166
\]
(see~\cite[Section~6.6.4]{Aus08}). With no flips we have~$m=1$, so~$f(b)=2\Phi(t(b))-1$ and the example requires~$f'(0)=2/\pi$. The first rule gives~$f'(0)=2c\sqrt{2/\pi}$ and the second gives~$f(b)=\gamma b$. Both slopes exceed~$2/\pi$, so both rules give~$P_C<7/8$ for all sufficiently small~$x>0$.

\begin{lemma}\label{lem:cube}
On the three-leaf star with~$r_C=1$ and $\max_i|b_i|\le 10^{-3}$, we have $Q_C\le 1/8$, with equality only at~$b=0$.
\end{lemma}
\begin{proof}
For $u=\max_i|b_i|\le 0.001$ the exponential rule gives
\[
 8Q_C \EQ 1-L^2\sum_i b_i^2-(L-L^2)\sum_{i<j} b_i b_j+E,\qquad |E| \LE 30u^3 .
\]
The quadratic being subtracted is at least
$(3L^2-L)\sum_i b_i^2/2>0.083u^2$ for~$u>0$. This proves \eqref{eq:shift} for this star on the whole small cube, with equality only at its center.

Indeed $|t_i|\le 0.676u$ and $|f(b_i)-Lb_i|\le2u^3$ by integrating the normal density. The independent product $\prod_i(1+f(b_i))$ differs from $1+L\sum b_i+L^2\sum_{i<j}b_i b_j$ by at most~$8u^3$. Integrate \eqref{eq:plackett} on the straight segment from independence. All correlations there have magnitude at most~$1.002u$. Conditioning on two thresholds changes the last mean by at most~$1.4u^2$ and reduces its variance by at most~$2.1u^2$, by inverting the two-by-two matrix. Its standardized threshold thus changes by at most~$2u^2$. Also $|2\pi\phi_2-1|\le3u^2$ by the density formula. Hence
\[
       |\partial_{R_{ij}}(8Q_C)-L(1+Lb_h)| \LE 3u^2 .
\]
Since $|R_{ij}+b_h+b_i b_j|\le2u^3$, each integrated term differs from $-Lb_h-Lb_i b_j-L^2 b_h^2$ by at most~$6u^3$. This proves the expansion. The smaller eigenvalue occurs on the plane orthogonal to~$(1,1,1)$, where $\sum_{i<j}b_i b_j=-\sum b_i^2/2$.
\end{proof}

\section{From a tree to a single path}\label{sec:long}
Section~\ref{sec:short} deals with clauses of length at most five by listing all possible tree shapes. For longer clauses we will keep just \emph{one path} in the tree. We first explain why this suffices, postponing the details of the Gaussian construction to Appendix~\ref{app:increments}.

Fix a row~$(k,\ell)$ with~$6\le k\le25$. Write~$\eta=\eta_{k,\ell}$,~$s=s_{k,\ell}$ and~$B=B_\ell$. Thus~$B=1/8$ for an ordinary row and~$B=1/(8q)$ for the only auxiliary row here,~$(6,1)$. By Proposition~\ref{prop:reduction} we may assume that~$\mu_C$ is laminar,~$r_C\le1-\eta$ and every singleton has probability greater than~$s$. Our goal is to prove
\[
 Q_C \LE B+\tfrac78(1-r_C-\eta).
\]
The two terms on the right will come from two separate estimates. For the first we choose a leaf, cut its path at an edge, and make~$k-1$ copies of the part below the cut. The copies use the same random variables above the cut and independent ones below it. We show that it suffices to bound the worst of these experiments. Copying changes the total weight of the tree. We compensate for this change by an exponential factor. Removing this factor costs at most the second term.

The experiment depends on just four numbers, regardless of the size of the tree. They are the largest marginal, the two conditional marginals of the chosen leaf, and the total weight above the cut.
\subsection{The pruned tree and the cut lemma}\label{sec:cut}
Relabel the variables so that~$p_k=\max_i p_i$. We will use~$p_i\le p_k$ to bound the remaining marginals. In the tree of Section~\ref{sec:uncrossing}, remove all nodes on the path from leaf~$k$ to the root, including both endpoints. These are precisely the sets containing~$k$. The leaves of the remaining forest are~$1,\ldots,k-1$. If the forest has several components, join their roots to a new root~$[k-1]$ of probability zero. Otherwise~$[k-1]$ is already the root. We call the resulting tree the \emph{pruned tree}.

For example, if~$S$ is a uniformly chosen singleton, removing the path leaves~$k-1$ isolated leaves, so we add a new root. In general, every surviving internal node keeps all its children, and a new root has at least two children. Thus the pruned tree has no unary nodes.

We now condition on~$k\notin S$. Give each node~$A$ weight~$\pi_A=\mu_C(A)/(1-p_k)$, its conditional probability. Since the sets containing~$k$ have total probability~$p_k$, we have
\[
 \sum_A\pi_A \EQ \Pr[S\ne\varnothing\mid k\notin S] \EQ \frac{r_C-p_k}{1-p_k}
 \LE b_0 \DEQ 1-\frac{\eta}{1-p_k}.
\]
For each leaf~$i<k$ let
\[
 y_i \EQ \Pr[i\in S\mid k\in S],\quad z_i \EQ \Pr[i\in S\mid k\notin S],
 \qquad p_i \EQ p_k y_i+(1-p_k)z_i.
\]
A \emph{cut} is an edge~$e$ on the path from the root to leaf~$i$. Let~$A$ be the endpoint of~$e$ closer to the root. Write~$P_e$ for the sum of the conditional probabilities of the nodes from the root through~$A$. These nodes are precisely the supersets of~$A$ in the pruned tree, so
\[
 P_e \EQ \sum_{D\supseteq A}\pi_D \EQ \Pr[A\subseteq S\mid k\notin S].
\]
The sum along the entire path to~$i$ is~$z_i$, so the nodes below~$e$ contribute~$z_i-P_e$.

Put~$d=s/(1-p_k)$. Each leaf of the pruned tree has conditional probability at least~$d$. Leaf~$i$ lies below~$e$, and the other~$k-2$ singleton events exclude~$i\in S$. Also,~$k\in S$,~$S=\varnothing$ and the~$k-1$ events~$S=\{i\}$ with~$i<k$ are pairwise disjoint. Hence
\begin{equation}\label{eq:domain}
\boxed{\begin{gathered}
 s \LE p_k \LE 1-(k-1)s-\eta,\quad 0 \LE y_i \LE 1,\quad p_i \LE p_k,\\
 d \LE z_i \LE 1-(k-2)d-\eta/(1-p_k),\quad 0 \LE P_e \LE z_i-d .
 \end{gathered}}
\end{equation}
\begin{figure}[!t]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(338,146)
\linethickness{0.55pt}
\qbezier(165,125)(131,113)(97,101)
\qbezier(165,125)(216,113)(267,101)
\qbezier(97,101)(74,86)(51,71)
\qbezier(97,101)(124,69)(151,37)
\qbezier(51,71)(33,54)(15,37)
\qbezier(51,71)(69,54)(87,37)
\qbezier(267,101)(241,69)(215,37)
\qbezier(267,101)(293,69)(319,37)
\put(165,125){\circle*{4}}\put(165,137){\makebox(0,0){$0.10$}}
\put(97,101){\circle*{4}}\put(87,110){\makebox(0,0)[r]{$0.12$}}
\put(267,101){\circle*{4}}\put(276,109){\makebox(0,0)[l]{$0.10$}}
\put(51,71){\circle*{4}}\put(41,77){\makebox(0,0)[r]{$0.08$}}
\multiput(15,37)(72,0){2}{\circle*{4}}
\multiput(151,37)(64,0){2}{\circle*{4}}
\put(319,37){\circle*{4}}
\put(15,25){\makebox(0,0){$1$}}\put(87,25){\makebox(0,0){$2$}}
\put(151,25){\makebox(0,0){$3$}}\put(215,25){\makebox(0,0){$4$}}\put(319,25){\makebox(0,0){$5$}}
\put(169,5){\makebox(0,0){\small Each singleton has conditional probability~$0.12$.}}
\linethickness{1.4pt}
\qbezier(128,121)(131,113)(134,105)
\qbezier(27,60)(33,54)(39,48)
\put(119,124){\makebox(0,0){$e$}}
\put(15,61){\makebox(0,0){$e'$}}
\end{picture}
\caption{A pruned tree on five leaves. The numbers at the internal nodes are conditional probabilities. The bars mark the cuts~$e$ and~$e'$.}\label{fig:cut}
\end{figure}

\begin{samepage}
In Figure~\ref{fig:cut},~$z_1=z_2=0.10+0.12+0.08+0.12=0.42$. The cut~$e$ lies on the paths to leaves~$1,2,3$ and has~$P_e=0.10$ on all three paths. The cut~$e'$ lies only on the path to leaf~$1$ and has~$P_{e'}=0.10+0.12+0.08=0.30$.
\end{samepage}

\lead{Random variables on the tree.}
Associate a random variable~$X_A$ with each node~$A$ of the pruned tree, including the leaves. These variables are mutually independent and may be vector-valued. The factors~$W_1,\ldots,W_k$ are bounded nonnegative \emph{real-valued} functions of these variables. Put~$W=\prod_{i=1}^k W_i$.

The factor~$W_k$ and a real-valued multiplier~$\Psi$ depend only on the root variable~$X_{[k-1]}$. For~$i<k$, the factor~$W_i$ may depend on all the variables along the path from the root to leaf~$i$. Thus every factor may use the root variable, and two leaves share the variables along the common part of their paths.

For instance, in Section~\ref{sec:outside} each internal node carries a Gaussian increment and each leaf its own Gaussian noise. The root variable also includes two independent standard normals~$Z$ and~$G$. The factor~$W_k=a+m\ind\{Z\ge-t_k\}$ uses only~$Z$ and takes the two values~$a$ and~$q=a+m$.

Fix a cut~$e$ on the path to leaf~$i$. Let~$A$ be the endpoint of~$e$ nearer the root. The variables \emph{above}~$e$ are those attached to the nodes on the path from the root through~$A$. The variables on the rest of the path to~$i$ are \emph{below}~$e$.

Let~$U_{i,e}$ be the conditional expectation of~$W_i$ given the variables above~$e$. In other words, we hold these variables fixed and average over the variables below~$e$. For example, to compute~$U_{1,e'}$ in Figure~\ref{fig:cut} we average only over~$X_{\{1\}}$, whereas for~$U_{1,e}$ we also average over~$X_{\{1,2\}}$ and~$X_{\{1,2,3\}}$.

\lead{Why consider a single cut?}
Keep the variables above~$e$ and make~$k-1$ independent copies of the variables below~$e$. Evaluate~$W_i$ on each copy. Given the variables above~$e$, the expected product of these~$k-1$ factors is~$U_{i,e}^{\,k-1}$.

To see how the copying changes the total weight, keep only the path to~$i$. Keep the part above~$e$ once and attach~$k-1$ copies of the part below~$e$. Each copy of a node~$A$ retains its original weight~$\pi_A$. The shared part has weight~$P_e$, and each copy below the cut has weight~$z_i-P_e$. Thus the total weight is
\[
 b_{i,e} \EQ P_e+(k-1)(z_i-P_e).
\]
This sum of weights can exceed one. For leaf~$1$ and cut~$e'$ in Figure~\ref{fig:cut}, the three shared nodes have total weight~$0.30$ and we take five copies of the leaf, each of weight~$0.12$. Comparing the two cuts gives
\[
 b_{1,e'} \EQ 0.30+5\cdot0.12 \EQ 0.90,\qquad
 b_{1,e} \EQ 0.10+5\cdot0.32 \EQ 1.70 .
\]

The original pruned tree has total weight at most~$b_0$. The difference~$b_{i,e}-b_0$ can have either sign. The multiplier~$\Psi$ lets us balance the tests for different cuts. For example, a positive constant~$\Psi$ gives more weight to the experiment with~$b_{i,e}>b_0$ and less to one with~$b_{i,e}<b_0$. When~$\Psi=0$, the lemma simply bounds~$\E[W]$ by the largest of the expectations~$\E[W_k U_{i,e}^{\,k-1}]$.
\begin{samepage}
\begin{lemma}[Cut lemma]\label{lem:cut}
For each leaf~$i<k$ and each edge~$e$ on its path, let
\[
 F_{i,e} \EQ \E\!\left[W_k\exp\!\big((b_{i,e}-b_0)\Psi\big)U_{i,e}^{\,k-1}\right].
\]
Then
\begin{equation}\label{eq:cut}
\E\!\left[W\exp\!\left(-\frac{1-r_C-\eta}{1-p_k}\Psi\right)\right] \LE \max_{i,e} F_{i,e}.
\end{equation}
\end{lemma}
\end{samepage}

\lead{How we will use the cut lemma.}
Suppose we have found factors~$0\le W_i\le q$ as above for which~$Q_C\le\E[W]$. Take~$\Psi$ integrable, as it will be in our application. Write~$u=p_k$ and let
\[
 b \EQ b_0-\sum_A\pi_A \EQ \frac{1-r_C-\eta}{1-u} \GE 0 .
\]
Since~$1\le e^{-b\Psi}+b\Psi$ and~$W\le q^{k-1}W_k$, the cut lemma gives
\[
 \begin{aligned}
 Q_C &\LE \E[W] \LE \E[We^{-b\Psi}]+b\,\E[W\Psi]\\
     &\LE \max_{i,e}F_{i,e}+b\,q^{k-1}\E[W_k\Psi^+].
 \end{aligned}
\]
It therefore suffices to prove the two bounds
\begin{equation}\label{eq:two-tests}
 \boxed{\quad
 F_{i,e}\LE B\quad\text{for every cut},\qquad
 q^{k-1}\E[W_k\Psi^+]\LE\tfrac78(1-u).
 \quad}
\end{equation}
Indeed,~$b\cdot\tfrac78(1-u)=\tfrac78(1-r_C-\eta)$. When~$1-r_C=\eta$, the second estimate is unnecessary. The first depends on a single path, and the second involves only the random variables at the root.
\begin{proof}[Proof of Lemma~\ref{lem:cut}]
The proof uses the mixed-norm H\"older inequality of Benedek and Panzone~\cite{BP61} (see also Grey~\cite[Proposition~3.1]{Gre15}). We give the argument explicitly. The key is to choose the cut probabilities so that the reciprocal exponents sum to one at every node.

If any~$F_{i,e}$ is infinite, the claim is immediate. Assume they are all finite. Choose a leaf~$i$ uniformly, then a cut~$e$ on its path so that \emph{each node occurs once on average} in the copies described above.

\lead{Choosing the cut.}
The path visits node~$A$ with probability~$|A|/(k-1)$. For any chosen leaf~$i\in A$ we therefore want~$A$ to occur~$(k-1)/|A|$ times on average. The node occurs once if it is above the cut and~$k-1$ times if it is below. We achieve the desired average by setting
\[
 \Pr[A\text{ is below the cut}\mid i\text{ is chosen}]
   \EQ \frac{(k-1)/|A|-1}{k-2}.
\]
These probabilities increase from zero at the root to one at the leaf. For an edge~$e$ from~$A$ to its child~$D$ and any~$i\in D$, the probability~$w_e$ of choosing~$(i,e)$ is the difference of the two cumulative probabilities divided by~$k-1$. Thus
\[
 w_e \EQ \frac{1}{k-2}\left(\frac{1}{|D|}-\frac{1}{|A|}\right).
\]

Let~$m_A(i,e)$ be the number of occurrences of~$A$, namely zero off the path, one above~$e$ and~$k-1$ below~$e$. Summing over pairs~$(i,e)$ gives
\[
 \sum_{i,e} w_e \EQ 1,\qquad
 \sum_{i,e} w_e m_A(i,e) \EQ 1,\qquad
 \sum_{i,e} w_e b_{i,e} \EQ \sum_A \pi_A.
\]
The last identity follows by multiplying the second by~$\pi_A$ and summing over~$A$.

\lead{Applying H\"older's inequality.}
The weights on the path to each leaf sum to~$1/(k-1)$. Since the exponent in~\eqref{eq:cut} is~$(\sum_A\pi_A-b_0)\Psi$, its integrand factors as
\[
 W\exp\!\left(-\frac{1-r_C-\eta}{1-p_k}\Psi\right)
 \EQ \prod_{i,e}
 \left(W_k e^{(b_{i,e}-b_0)\Psi} W_i^{\,k-1}\right)^{w_e}.
\]
Integrate one variable at a time, starting at the leaves and ending at the root. At node~$A$, pull out the factors whose paths avoid~$A$. Apply H\"older to the remaining factors with reciprocal exponents~$w_e m_A(i,e)$. These sum to one by construction.

Follow a single pair~$(i,e)$. Below~$e$ the reciprocal exponent is~$(k-1)w_e$. Raising the factor to the H\"older exponent cancels the entire power on~$W_i$, so these integrations just replace~$W_i$ by~$U_{i,e}$. Above~$e$ the reciprocal exponent is~$w_e$, so we now average~$U_{i,e}^{\,k-1}$. The root lies above every cut. Integrating over its variable last brings in the factors~$W_k$ and~$e^{(b_{i,e}-b_0)\Psi}$. We obtain
\[
 \E\!\left[W\exp\!\left(-\frac{1-r_C-\eta}{1-p_k}\Psi\right)\right]
 \LE \prod_{i,e} F_{i,e}^{\,w_e} \LE \max_{i,e} F_{i,e}. \qedhere
\]
\end{proof}

\subsection{Gaussian variables on the pruned tree}\label{sec:outside}
We now construct the factors~$W_i$. The only feature of the construction we need for the cut lemma is that a leaf uses the random variables on its own path. To bound~$Q_C$, we also need the new Gaussian variables to be at least as correlated as the original ones.

Recall the Gaussian vector~$\bZ=(Z_1,\ldots,Z_k)$ from Section~\ref{sec:trees}. In rounding we compare its coordinates with the thresholds~$t_i=t(1-2p_i)$ before flipping any bits. Since~$\bZ$ is centered and Gaussian, changing all the signs at once leaves its distribution unchanged. Thus
\[
 Q_C \EQ \E\!\left[\prod_{i=1}^k Q_i(Z_i)\right]
      \EQ \E\!\left[\prod_{i=1}^k Q_i(-Z_i)\right],
 \qquad Q_i(-Z_i) \EQ a+m\ind\{t_i+Z_i\ge0\}.
\]
The last form gives a plus sign in the conditional probability below.

\lead{Keeping the variable of largest marginal.}
Put~$Z=Z_k$. For~$i<k$ let~$c_i=\E[Z_iZ]$. The conditional mean of~$Z_i$ given~$Z$ is~$c_i Z$, since the residual~$Z_i-c_i Z$ is jointly Gaussian with~$Z$ and has zero covariance with it. We keep~$c_i Z$ and replace the residual by a sum of independent Gaussian variables on the path to~$i$.

Let~$G$ be a second common standard normal. Give each internal node~$A$ a centered Gaussian increment~$\xi_A$ and each leaf~$i$ a centered Gaussian noise~$\xi_i$. Take all these variables, including~$Z$ and~$G$, to be mutually independent. Let~$G_i$ be the sum of the increments~$\xi_A$ at internal nodes on the path from the root to~$i$. We take~$\widehat Z_k=Z$ and, for~$i<k$, put
\[
 \widehat Z_i \EQ c_i Z+\frac{\sqrt{1-u}}{\sigma_i}
   \underbrace{\bigl(g_i G+h_i G_i+\xi_i\bigr)}_{\widehat V_i},
 \qquad \sigma_i \EQ \sqrt{p_i(1-p_i)} .
\]
Here~$g_i$ and~$h_i$ are real coefficients still to be chosen. The coefficient~$g_i$ controls how much of~$G$ leaf~$i$ uses. The coefficient~$h_i$ multiplies the sum of all increments along its path. Thus for distinct leaves~$i,j$,
\[
 \E[\widehat V_i\widehat V_j] \EQ g_i g_j+h_i h_j\,\E[G_iG_j].
\]
Only the increments on the common part of the paths contribute to~$\E[G_iG_j]$. The private noise~$\xi_i$ allows us to adjust the variance at leaf~$i$ without changing any of these covariances.

\begin{lemma}[Gaussian comparison on the pruned tree]\label{lem:increments}
One can choose the coefficients and the increment variances so that all~$\widehat Z_i$ are standard normal and
\[
 \E[\widehat Z_i\widehat Z_j]\GE\E[Z_i Z_j]\qquad(i\ne j).
\]
For fixed~$u,s$ the coefficients~$g_i,h_i$ depend only on~$y_i,z_i$. The variance of the sum of the increments above any cut~$e$ on this path is a function~$\mathcal V_{y_i}(P_e)$ of~$y_i,P_e$ alone. Each private noise has positive variance.
\end{lemma}

Appendix~\ref{app:increments} proves the lemma and gives the formulas for~$g_i,h_i$ and~$\mathcal V_y$ in~\eqref{eq:coefficients} and~\eqref{eq:increments}. The same Gaussian vector works for \emph{all} cuts.

For the factors in Lemma~\ref{lem:cut} take~$W_i=Q_i(-\widehat Z_i)=a+m\ind\{t_i+\widehat Z_i\ge0\}$. By Lemmas~\ref{lem:comparison} and~\ref{lem:increments},
\[
 Q_C \EQ \E\!\left[\prod_{i=1}^k Q_i(-Z_i)\right]
 \LE \E\!\left[\prod_{i=1}^k Q_i(-\widehat Z_i)\right]
 \EQ \E\!\left[\prod_{i=1}^k W_i\right] \EQ \E[W].
\]
The factors have the required dependence on the pruned tree. Take~$X_{[k-1]}=(Z,G,\xi_{[k-1]})$ at the root,~$X_A=\xi_A$ at the other internal nodes, and~$X_{\{i\}}=\xi_i$ at the leaves. If the root has probability zero, only its increment vanishes. In particular,~$W_k$ depends only on~$Z$, and~$W_i$ for~$i<k$ uses only the variables on the path to~$i$.

\lead{What is known above a cut?}
Fix a leaf~$i$ and a cut~$e$. Write~$y=y_i$,~$z=z_i$,~$P=P_e$, and~$p=p_i=uy+(1-u)z$. Then
\[
 \widehat Z_i \EQ
 \underbrace{cZ+\gamma G+\zeta N}_{\Xi}
       +\sqrt{1-R}\,N',\qquad R \EQ c^2+\gamma^2+\zeta^2 .
\]
Here~$\Xi$ is the part known above the cut. The term~$\zeta N$ comes from the increments above~$e$, and the last term from the increments below~$e$ and the private noise. The four normals~$Z,G,N,N'$ are independent and standard, and~$R<1$. If~$\zeta=0$, we can take~$N$ to be a fresh standard normal. By~$p_{ik}=uy$ and the construction,
\[
 c \EQ c_i \EQ \frac{\sqrt{u(1-u)}}{\sigma_i}(y-z),\quad
 \gamma \EQ \frac{\sqrt{1-u}}{\sigma_i}g_i,\quad
 \zeta \EQ \frac{\sqrt{1-u}}{\sigma_i}h_i\sqrt{\mathcal V_y(P)}.
\]
Given the variables above the cut,~$t_i+\widehat Z_i\ge0$ with probability~$\Phi((t_i+\Xi)/\sqrt{1-R})$. Hence
\[
 U_{i,e} \EQ H\left(\frac{t(1-2p)+\Xi}{\sqrt{1-R}}\right),
 \qquad H(t) \EQ a+m\Phi(t).
\]
This is why the rest of the tree no longer enters the calculation. For fixed~$k,\ell$, all the coefficients in this expression are functions of~$u,y,z,P$.
\subsection{The two estimates}\label{sec:multiplier}
It remains to choose one multiplier~$\Psi$ for the whole tree and verify~\eqref{eq:two-tests}. Put
\[
 J \EQ b_{i,e}-b_0 \EQ (k-1)z-(k-2)P-1+\frac{\eta}{1-u}.
\]
For fixed~$Z,G$, increasing~$\Psi$ makes the first bound in~\eqref{eq:two-tests} harder for cuts with~$J>0$ and easier for cuts with~$J<0$. We allow~$\Psi$ to depend on~$Z,G$ so we can balance these cuts differently for different values of the common variables. A quadratic has the advantage that multiplication by~$e^{J\Psi}$ preserves the Gaussian form of the density.

We use~$\Psi=\tau+a_Z Z+a_G G+\chi(Z+G)^2/2$. The following choice works throughout~\eqref{eq:domain} for all twenty ordinary rows and the auxiliary row~$(6,1)$. Set~$\theta_k=2^{6-k}$ and take
\[
 \boxed{\quad
 (\tau,a_Z,a_G,\chi) \EQ \frac{26-k}{821}
  \bigl(72-75u,\ 5+23u,\ 23u+8(\theta_k-2),\ -10\bigr).
 \quad}
\]
The coefficients are affine in~$u$. We fitted the integers to a sample of cuts and then verified the inequalities on the full domains. Appendix~\ref{app:weight} explains the choice of the quadratic term.

\lead{The estimate at the root.}
To bound the second expression in~\eqref{eq:two-tests} over an interval of values of~$u$, let~$u_0$ be its left endpoint and put
\[
 \overline Q \EQ a+m\ind\{Z\ge-t(1-2u_0)\},\qquad
 M_j \EQ \E[\overline Q\,\Psi^j]\quad (j \EQ 0,1,2).
\]
As~$u$ increases,~$t(1-2u)$ decreases, so~$W_k\le\overline Q$ for each~$Z$. To bound the absolute value term in~$2\Psi^+=\Psi+|\Psi|$, apply Cauchy--Schwarz to~$\sqrt{\overline Q}$ and~$\sqrt{\overline Q}\,|\Psi|$. This gives
\[
 \E[\overline Q\,|\Psi|] \LE
 \sqrt{\E[\overline Q]\,\E[\overline Q\,\Psi^2]} \EQ \sqrt{M_0 M_2}.
\]
It follows that
\begin{equation}\label{eq:remove-weight}
 q^{k-1}\E[W_k\Psi^+] \LE q^{k-1}\E[\overline Q\,\Psi^+]
 \LE \frac{q^{k-1}}2\bigl(M_1+\sqrt{M_0 M_2}\bigr)
 \LE \tfrac78(1-u).
\end{equation}
Section~\ref{sec:cut-check} verifies the last inequality by checking the endpoints of a few intervals.

\lead{The estimate for one cut.}\label{sec:integral}
Write~$S_J=\E[e^{J\Psi}]$ and multiply the Gaussian density by~$e^{J\Psi}/S_J$. The new distribution is Gaussian, since we have changed its log density by a quadratic. Indeed, for~$X_+=(Z+G)/\sqrt2$ the quadratic term~$-X_+^2/2$ in the exponent becomes~$-D_0 X_+^2/2$, where
\[
 D_0 \DEQ 1-2J\chi \EQ 1+\frac{20J(26-k)}{821} \GE \frac{421}{821} \GT 0
\]
because~$J\ge-1$. The quadratic part in the other directions is unchanged, so the density can indeed be normalized. Appendix~\ref{app:weight} gives the normalizing constant, means and covariances by completing the square. Under the new distribution~$F_{i,e}/S_J$ is simply the expectation of~$W_k U_{i,e}^{\,k-1}$.

\lead{Why one normal variable suffices.}
All~$k-1$ copies have the same known part~$\Xi$ and independent noises of variance~$1-R$. The change of density involves only~$Z,G$ and leaves these noises independent of~$\Xi$ and~$Z$. Consequently, given~$\Xi$, the copies and~$Z$ are independent. We can therefore compute the conditional expectation of each factor separately and integrate over~$\Xi$.

Let~$X$ be~$\Xi$ standardized under the new distribution. Standardize the copies and~$Z$ as well. Write~$r$ for the correlation between two copies and~$\rho$ for the correlation between~$Z$ and~$X$. Each standardized copy has the form~$\sqrt r\,X+\sqrt{1-r}\,N'$ with its own independent~$N'$. Write~$T',U'$ for the adjusted thresholds of a copy and of~$Z$, respectively. To adjust a threshold we add the new mean and divide by the new standard deviation, since our event is~$t_i+\widehat Z_i\ge0$. Thus the first bound in~\eqref{eq:two-tests} becomes
\begin{equation}\label{eq:integral}
\boxed{\quad S_J\,\E_{X\sim\N(0,1)}\left[
    H\left(\frac{T'+\sqrt r\,X}{\sqrt{1-r}}\right)^{k-1}
    H\left(\frac{U'+\rho X}{\sqrt{1-\rho^2}}\right)\right] \LE B.
     \quad}
\end{equation}

We have~$0<r<1$. The case~$|\rho|=1$ occurs exactly when~$y=P=0$, in which case~$\rho=-1$ (Appendix~\ref{app:weight}). At a vanishing denominator interpret~$H(t/0)$ as~$a+m\ind\{t\ge0\}$ almost surely. The same convention applies to the upper bounds with~$r=1$ in Section~\ref{sec:cut-check}.

\lead{Conclusion.}
Section~\ref{sec:cut-check} verifies~\eqref{eq:integral} over the four parameters~$u,y,z,P$ in~\eqref{eq:domain}. Together with~\eqref{eq:remove-weight}, this proves~\eqref{eq:two-tests}, giving~$Q_C\le B+\tfrac78(1-r_C-\eta)$. The argument works for any smaller~$B$ for which~\eqref{eq:integral} holds.
\section{The computer-assisted proof}\label{sec:verification}
\setlength{\parskip}{4pt plus 1pt minus 1pt}
We must prove inequalities for all choices of several real parameters. We use interval arithmetic and recursive subdivision, as in Zwick's analysis of MAX 3-SAT~\cite[Sections~5 and~6]{zwick02} and the subsequent work on MAX DI-CUT~\cite[Section~4.4, Algorithm~3]{BHPZ23} and MAX 2-SAT~\cite[Section~2.6 and Appendix~A.1]{BHZ24}. The latter two references are to the full versions. For an introduction to interval arithmetic see Moore, Kearfott and Cloud~\cite{MKC09}.

\lead{Checking a box.}
A \emph{box} is a product of closed intervals, one for each parameter. We cover the domain by boxes. On a box~$D$, interval arithmetic gives an interval containing every possible value of an expression on~$D$. Each operation encloses all results obtained by choosing its arguments from their respective intervals, with the endpoints rounded outwards to allow for numerical error. Thus, to prove~$f\le B$ on~$D$, it suffices that the upper endpoint of the interval for~$f$ be at most~$B$.

If the bound is inconclusive, we bisect one of the intervals and repeat the test on both smaller boxes. The two closed boxes cover their parent and share the splitting face. We may also discard a box if it contains no feasible point or, when looking for a negative minimum, if we can exclude such a minimum throughout the box. Once every terminal box has been dealt with, the claim follows for the entire domain.

\lead{Why subdivide?}
For~$0\le x\le1$, evaluating~$x(1-x)$ by interval arithmetic gives~$[0,1]$, since each factor ranges over~$[0,1]$. On each half of the interval one of the factors is at most~$1/2$, so we get the better bound~$[0,1/2]$. Subdivision alone may still fail at equality. On~$[1/2,1/2+h]$, for~$0<h\le1/2$, the same calculation gives the upper bound~$(1/2+h)/2$, which exceeds the true maximum~$1/4$ for every~$h>0$. A similar difficulty near the tight three-literal distribution explains the separate argument in Section~\ref{sec:triple}.

\lead{The checks in this paper.}
For pairs we bound the probability directly. For lengths three through five we also use the necessary conditions at a minimum from Section~\ref{sec:transfers}. For lengths six through twenty-five we check scalar inequalities and a one-dimensional integral. Some of the bounds are stronger than~\eqref{eq:shift}. We give the constants below and use the improvement in Section~\ref{sec:margin}.
\subsection{Clauses of length two}\label{sec:pairs}
Recall~$H(t)=a+m\Phi(t)$ and put~$D=m^2/(2\pi)$. For a clause~$C$ of length two with thresholds~$u,v$ and correlation~$r$, integrate~\eqref{eq:plackett} from independence. Substitute~$z=\sin x$. Then~$dz=\cos x\,dx$ and~$\sqrt{1-z^2}=\cos x$ on the interval of integration, so the two factors cancel. Thus
\begin{equation}\label{eq:pair}
 Q_C \EQ H(u)H(v)+D\int_0^{\arcsin r}
 \exp\!\left(-\frac{u^2-2uv\sin x+v^2}{2\cos^2 x}\right)\,dx .
\end{equation}
The exponential is at most~$1$, so the formula extends to~$r=\pm1$ by continuity. For~$r\ge0$ the correction to~$H(u)H(v)$ is at most~$D\arcsin(r)\exp(-\max(u^2,v^2)/2)$. Indeed,
\[
 u^2-2uv\sin x+v^2 \EQ u^2\cos^2 x+(v-u\sin x)^2
 \GE \max(u^2,v^2)\cos^2 x ,
\]
where the last step uses symmetry in~$u,v$.

\subsubsection*{An elementary upper bound for negative correlations}
For~$r<0$ put~$z=\min(-r,0.999)$. Replacing~$r$ by~$-z$ can only increase~$Q_C$. Set~$\theta=\arcsin z$ and~$w=\sqrt{(1+z)/(1-z)}$. Changing~$x$ to~$-x$ in~\eqref{eq:pair} shows that at correlation~$-z$ we subtract from~$H(u)H(v)$ the quantity
\[
 D\int_0^\theta
 \exp\!\left(-\frac{(u+v)^2}{4(1-\sin x)}
             -\frac{(u-v)^2}{4(1+\sin x)}\right)\,dx .
\]
Jensen's inequality gives
\[
 Q_C \LE H(u)H(v)-D\theta
   \exp\left(-\frac{(u+v)^2(w-1)+(u-v)^2(1-1/w)}{4\theta}\right).
\]
Indeed the two integrals of $1/(1\mp\sin x)$ are~$w-1$ and~$1-1/w$, by differentiating~$\tan x\pm\sec x$.

\subsubsection*{The two pair bounds}
We check~\eqref{eq:shift} for~$(2,0)$ and~$(2,3)$, with~$\eta_{2,0}=0$ and~$\eta_{2,3}=753/16384$, respectively. Order the marginals so that~$0\le p\le p'\le1$. The possible SDP values are~$p'\le r_C\le\min(1,p+p')$. If either truth indicator is constant we use an independent score, so~$r=0$. Otherwise~$p_{12}=p+p'-r_C$ gives the correlation
\[
               r \EQ \frac{p+p'-pp'-r_C}{\sqrt{p(1-p)p'(1-p')}} .
\]
Use the thresholds at the lower endpoints of the marginal intervals. To bound~$r$ from above, take the lower endpoint of the interval for~$r_C$ and the upper endpoints for~$p,p'$, capping both at this value of~$r_C$. Indeed, at fixed marginals~$r$ decreases with~$r_C$. At fixed~$r_C$, the sign of~$\partial_p r$ is that of $(1-p)(1-p')-(1-2p)(1-r_C)\ge0$, and similarly for~$p'$. On the boundary~$p'=r_C$ we have~$r=\sqrt{(1-r_C)p/(r_C(1-p))}$, which increases as~$r_C$ decreases until~$p=r_C$. If this upper bound has a zero denominator, use~$1$, or~$0$ when~$r_C=1$.

Intersect the box with the linear constraints. Use the better of the pair bound and~$qH(v)$, and compare it with the right side of~\eqref{eq:shift} at the largest admissible~$r_C$. If the comparison is inconclusive, bisect the longest side. Using ball arithmetic (Section~\ref{sec:arithmetic}), we visited~$1{,}972{,}573$ boxes for~$\ell=0$ and~$167{,}661$ for~$\ell=3$. Neither calculation requires derivative tests.

\subsubsection*{Pairs inside larger products}
When a pair occurs inside a larger product we need both upper and lower bounds. To get a lower bound from an upper bound, replace the second Gaussian variable and its threshold by their negatives. The two versions of the second factor sum to one almost surely, so the corresponding expectations sum to~$H(u)$.

For~$|r|\le 0.67$ and~$|u|,|v|\le4$, we can also use a short series. Let~$\mathrm{He}_j$ denote the \emph{probabilists' Hermite polynomial} of degree~$j$, defined by
\[
 \exp(xt-t^2/2) \EQ \sum_{j\ge0}\mathrm{He}_j(x)\frac{t^j}{j!}.
\]
The first four polynomials are~$1$,~$x$,~$x^2-1$ and~$x^3-3x$. These are the ones needed for the first four terms of the correction
\[
 Q_C-H(u)H(v) \EQ m^2\phi(u)\phi(v)\sum_{j\ge1}
    \frac{r^j}{j!}\mathrm{He}_{j-1}(u)\,\mathrm{He}_{j-1}(v).
\]

To see this, let~$X,Y$ be jointly Gaussian standard normals with correlation~$r$. Multiplying the generating functions at~$(X,t)$ and~$(Y,s)$ and taking expectations gives~$\exp(rts)$. Comparing coefficients gives
\[
 \E[\mathrm{He}_i(X)\mathrm{He}_j(Y)] \EQ \ind\{i=j\}\,j!\,r^j.
\]
In particular, the polynomials~$\mathrm{He}_j/\sqrt{j!}$ form an orthonormal basis for the standard Gaussian measure. To see completeness, suppose~$f$ is square-integrable and orthogonal to all polynomials. Expanding the exponential gives~$\E[f(X)e^{itX}]=0$ for all real~$t$. Termwise integration is justified by Cauchy--Schwarz since~$\E[e^{2|tX|}]<\infty$. Uniqueness of the Fourier transform now gives~$f=0$ almost everywhere.

Expand the factors~$a+m\ind\{X\le u\}$ and~$a+m\ind\{Y\le v\}$ in this basis. For~$j\ge1$ their coefficients follow from
\[
 \int_{-\infty}^u\mathrm{He}_j(x)\phi(x)\,dx
 \EQ -\phi(u)\mathrm{He}_{j-1}(u),
\]
since~$\phi(x)\mathrm{He}_j(x)=(-1)^j\phi^{(j)}(x)$ by expanding~$\phi(x-t)$. The constant terms give~$H(u)H(v)$ and the others give the series above. By Cauchy--Schwarz and the variance bound~$1/4$ for indicators, the absolute error after the fourth term is at most~$m^2|r|^5/4\le 0.18|r|^5$. Section~\ref{sec:quadrature} also applies to pairs.
\subsection{Enclosing a multivariate normal probability}\label{sec:quadrature}
For~$2\le k\le5$, let~$\bZ=(Z_1,\ldots,Z_k)$ be a centered Gaussian vector with positive definite correlation matrix~$R$ and standard normal coordinates. Fix~$i$. We use a parameter~$s\in[0,1]$ to interpolate between independence of~$Z_i$ and the original distribution. To do so, multiply~$R_{ij}$ and~$R_{ji}$ by~$s$ for every~$j\ne i$, leaving all other entries unchanged. Denote the resulting matrix by~$R(s)$ and put~$F(s)=Q_C(\bt,R(s))$.

Under~$R(0)$, the~$i$th coordinate is uncorrelated with each of the others and hence independent of them jointly. Its marginal distribution and the joint distribution of the remaining coordinates are unchanged. Thus, taking both expectations on the right under the original distribution, we get
\[
 F(0) \EQ \underbrace{\E[Q_i(Z_i)]}_{H(t_i)}
       \,\E\!\left[\prod_{j\ne i}Q_j(Z_j)\right].
\]
The first factor~$H(t_i)=a+m\Phi(t_i)$ is the probability that literal~$i$ is false. The second is the probability that all the other literals are false. We can evaluate it recursively using one fewer variable.

At~$s=1$ we recover the original probability. As~$R(s)=(1-s)R(0)+sR$ is positive definite throughout, the chain rule and~\eqref{eq:plackett} give
\begin{equation}\label{eq:recursion}
F(1) \EQ F(0)+\int_0^1 \sum_{j\ne i} R_{ij}\,
    \frac{\partial Q_C}{\partial R_{ij}}\bigg|_{R(s)} ds .
\end{equation}
Each derivative in the integral involves a conditional expectation with two fewer Gaussian variables. We next bound the error of numerical integration before evaluating any of these expectations.

\subsubsection*{One correlation controls the error}
Let~$\lambda^2$ be the variance of the best linear predictor of~$Z_i$ from the other coordinates under~$R$. When~$\lambda=0$ the variable~$Z_i$ is already independent of the others, so~$F$ is constant. Otherwise divide the predictor by~$\lambda$ to obtain a standard normal~$Y$. To realize~$R(s)$, leave the other coordinates unchanged and replace~$Z_i$ by
\[
              s\lambda Y+\sqrt{1-s^2\lambda^2}\,N,\qquad
              \lambda^2 \EQ 1-1/(R^{-1})_{ii}.
\]
Here~$N$ is a standard normal independent of all the other coordinates. The formula for~$\lambda^2$ follows since the conditional variance of~$Z_i$ given the other coordinates is~$1/(R^{-1})_{ii}$, as seen by completing the square in the Gaussian density. The replacement has variance one and its covariance with each other coordinate is multiplied by~$s$. Its correlation with~$Y$ is~$s\lambda$. Thus~$F(s)$ is the expectation of the product of two random variables~$U$ and~$V$. Here~$U$ is~$Q_i$ evaluated at the replacement and~$V=\E[\prod_{j\ne i}Q_j(Z_j)\mid Y]$.

Expand both functions in the normalized Hermite basis of Section~\ref{sec:pairs}. Let~$c_j$ be the product of their coefficients of degree~$j$. Since the two standard normal arguments have correlation~$s\lambda$,
\[
 F(s) \EQ F(0)+\sum_{j\ge1} c_j (\lambda s)^j .
\]
The sum of the squares of the nonconstant coefficients of each function equals its variance. A random variable whose values lie in an interval of length~$L$ has variance at most~$L^2/4$, as its distance from the midpoint is at most~$L/2$. Since~$U\in[a,q]$ and~$V\in[a^{k-1},q^{k-1}]$, Cauchy--Schwarz gives
\begin{equation}\label{eq:hermite-sum}
 \sum_{j\ge1}|c_j|
 \LE \sqrt{\operatorname{Var}(U)\operatorname{Var}(V)}
 \LE \frac{m(q^{k-1}-a^{k-1})}{4}
 \LE \frac{m^2}{4} \EQ \frac{121}{676} \LT 0.18 .
\end{equation}
Here~$q+a=1$ and~$q-a=m$, so factoring the difference of powers and using the binomial theorem gives
\[
 q^{k-1}-a^{k-1} \LE (q-a)(q+a)^{k-2} \EQ m .
\]

\subsubsection*{The error of Gauss quadrature}
Recall that~$s$ scales the correlations of one Gaussian coordinate with all the others. At~$s=0$ this coordinate is independent of the others, and at~$s=1$ all the original correlations are restored. To compute the change in~$F$ we integrate~$F'$ as in~\eqref{eq:recursion}.

A quadrature rule approximates an integral by a weighted sum of function values. The \href{https://dlmf.nist.gov/3.5\#v}{Gauss--Legendre rule} gives
\[
 F(1)-F(0) \EQ \int_0^1 F'(s)\,ds \APX \sum_{i=1}^n w_i F'(s_i).
\]
The~$n$ evaluation points~$s_1,\ldots,s_n$, called \emph{nodes}, are the roots in~$(0,1)$ of the shifted Legendre polynomial~$L_n(s)=P_n(2s-1)$, where~$P_n$ is the usual Legendre polynomial on~$[-1,1]$. We choose the weights~$w_i$ so that the sum equals the integral of the polynomial of degree less than~$n$ that interpolates~$F'$ at these nodes.

Why these particular nodes? The polynomial~$L_n$ is orthogonal on~$[0,1]$ to every polynomial of degree less than~$n$. Any polynomial of degree at most~$2n-1$ can be written as~$A L_n+B$, where~$A,B$ have degree less than~$n$. The first term vanishes at all the nodes and has integral zero. The rule integrates~$B$ exactly, so it is exact through degree~$2n-1$.

\lead{The error for our integrand.}
Since~$\lambda<1$, we can differentiate the series for~$F$ term by term on~$[0,1]$, obtaining
\[
 F'(s) \EQ \sum_{j\ge1}c_j\lambda^j\,j s^{j-1}.
\]
It therefore suffices to understand the quadrature error for each monomial in this sum. For~$j\ge1$, let~$d_j$ be the exact integral of~$j s^{j-1}$ minus its quadrature approximation. Thus
\[
 d_j \DEQ \int_0^1 j s^{j-1}\,ds-\sum_{i=1}^n w_i\,j s_i^{j-1}
     \EQ 1-j\sum_{i=1}^n w_i s_i^{j-1}.
\]
The quadrature error for~$F'$ is therefore~$\sum_{j\ge1}c_j\lambda^j d_j$. The first~$2n$ terms vanish because~$j s^{j-1}$ has degree~$j-1$. For example, the one-node rule uses the midpoint~$1/2$. It integrates~$1$ and~$2s$ exactly and gives~$3/4$ for~$3s^2$. Thus~$d_1=d_2=0$ and~$d_3=1/4$.

To use~\eqref{eq:hermite-sum}, we seek a bound on~$\lambda^j d_j$ that is uniform in~$j$. It turns out that~$d_j$ is nondecreasing in~$j$ and that we can sum the increments explicitly. Put~$d_0=0$. For~$0\le t<1$, multiplying the generating function of the errors by~$1-t$ gives the generating function of their increments,
\[
 \begin{aligned}
  \sum_{j\ge1}(d_j-d_{j-1})t^j
     &\EQ (1-t)\sum_{j\ge1}d_jt^j\\
     &\EQ t\left(1-(1-t)\sum_{i=1}^n \frac{w_i}{(1-ts_i)^2}\right)\\
     &\EQ t^{2n+1}\prod_{i=1}^n\left(\frac{1-s_i}{1-ts_i}\right)^2 .
 \end{aligned}
\]
The second equality uses~$\sum_{j\ge1}j x^{j-1}=1/(1-x)^2$. To see the last equality, put the expression in parentheses over the common denominator~$\prod_{i=1}^n(1-ts_i)^2$. Its numerator has degree at most~$2n$. Since the first~$2n$ errors vanish, this numerator must be a constant times~$t^{2n}$. Evaluating it at~$t=1$ gives the constant.

The product has nonnegative Taylor coefficients, so every increment~$d_j-d_{j-1}$ is nonnegative. Since~$0\le\lambda<1$,
\[
 \lambda^j d_j \EQ \sum_{p=1}^j\lambda^j(d_p-d_{p-1})
 \LE \sum_{p\ge1}\lambda^p(d_p-d_{p-1}).
\]
The right side is the preceding product including the factor~$t^{2n+1}$, evaluated at~$t=\lambda$. Multiplying by~$|c_j|$, summing over~$j$ and using~$\sum_{j\ge1}|c_j|<0.18$ from~\eqref{eq:hermite-sum} gives the following upper bound on the absolute error in~\eqref{eq:recursion}.
\begin{equation}\label{eq:quadrature}
\boxed{\quad 0.18\,\lambda^{2n+1}\prod_{i=1}^n\left(\frac{1-s_i}{1-\lambda s_i}\right)^2
   \EQ \frac{0.18\,\lambda^{2n+1}}{\big(\sum_{j=0}^n \binom{n}{j}^{\!2}(1-\lambda)^j\big)^2}.\quad}
\end{equation}
For the last equality, recall that~$L_n$ has roots~$s_i$ and~$L_n(1)=1$. Applying the product rule to Rodrigues' formula gives
\[
 L_n(s) \EQ \frac1{n!}\frac{d^n}{ds^n}\big[s^n(s-1)^n\big]
          \EQ \sum_{j=0}^n\binom nj^2 s^{n-j}(s-1)^j .
\]
Evaluate~$\lambda^n L_n(1/\lambda)$ first using the roots and then using this sum. The identity extends to~$\lambda=0$ by continuity. The bound increases with~$\lambda$. We round~$\lambda$ upwards to a multiple of~$1/1024$ and add \eqref{eq:quadrature} at each integration, carrying all earlier errors forward.

\subsection{Verification for three to five literals}\label{sec:short-check}
Use the joint probabilities~$p_A$ of Section~\ref{sec:uncrossing} and write~$R$ for the root. As before,~$d_A$ is the number of children of~$A$ minus one, so~$d_i=-1$ at leaves. The free coordinates are the marginals~$p_i$, the probability~$1-r_C$ of the empty set, and~$z_A=p_A-p_R$ for proper internal nodes. Substituting~$p_A=p_R+z_A$ for these nodes in~\eqref{eq:tree-normalization} and using~$\sum_{A\ {\rm internal}}d_A=k-1$ gives
\[
    (k-1)p_R \EQ \sum_i p_i-r_C-\sum_{A\ {\rm proper\ internal}}d_A z_A .
\]
For each~$k\in\{3,4,5\}$ we consider all the trees~$T_{k,i}$ in Figure~\ref{fig:short-shapes}. After contracting the proper internal nodes with probability zero, we can impose equality in~\eqref{eq:transfer} at each remaining proper internal node. The root may still have probability zero. For siblings with identical shapes we may order their joint probabilities, since exchanging their labels does not change the objective. Check $r_C=1-\eta$ separately from $r_C\le1-\eta$ with~$\lambda=7/8$.

\subsubsection*{Three ways to finish a box}
\lead{1. Feasibility.} Start the marginals at~$[s,1-\eta-(k-1)s]$. Each~$z_A$ starts between zero and the marginal upper bound less~$s$. The singleton events are disjoint, so~$ks\le r_C\le1-\eta$. Intersect with the linear inequalities. To bound~$p_A$ with~$z_A$ fixed, cap ancestor coordinates at~$z_A$ for a lower bound, and raise descendant coordinates to~$z_A$ for an upper bound. Both bounds increase with~$z_A$ since $\sum_{D\text{ internal}}d_D=k-1$.

\lead{2. Probability.} Use~$q^{k-l}$ times an upper bound for any~$l$ factors. A quick bound on their expectation is the independent product plus
\[
        D q^{l-2}\sum_{i<j}\arcsin((R_{ij})^+),\qquad D \EQ m^2/(2\pi).
\]
For the corresponding lower bound, add only the terms $\arcsin(\min(R_{ij},0))$ with the same prefactor to the independent product. Both follow by integrating \eqref{eq:plackett}. For more accuracy, raise thresholds and correlations to their upper endpoints and apply \eqref{eq:recursion}. One may further raise negative correlations towards zero. In the five-literal test at~$1-r_C=\eta_{5,1}$, we start with up to four quadrature nodes and may refine to six. We also try multiplying negative upper correlation bounds by~$0.66$ or~$0.33$. For a lower bound, lower the thresholds and correlations to their lower endpoints. A comparison requires a valid endpoint matrix. Interval elimination with positive pivots verifies this and gives the unexplained variance~$1-\lambda^2$ of Section~\ref{sec:quadrature} as the last pivot. A failed test may always return~$[0,1]$.

\lead{3. Derivatives.} Intersect the multiplier conditions \eqref{eq:transfer}, using Sections~\ref{sec:pairs} and~\ref{sec:quadrature} also for the conditional expectations. Compute the gradient in the node probabilities~$p_A$. It is~$-g_i$ at a leaf and the sum of~$W_{ij}$ for pairs separated at an internal node. Convert by the displayed linear map to the gradient~$G$ of $Q_C-\tfrac78(1-r_C-\eta)$ in the free coordinates. At a feasible midpoint~$x_0$ a further upper bound is the value there plus
\[
             \sup_{g\in G,\,x\text{ in box}}g\cdot(x-x_0).
\]
Integrate the gradient on the segment to see this. Sibling ordering is unnecessary on this segment. An equality box of the three-leaf star uses Section~\ref{sec:triple} when~$r_C=1$ and all $|p_i-1/2|\le 0.00049$. Bisect unresolved boxes into two closed boxes. For parallel runs assign each surviving path at depth 18 to its binary index modulo the number of parts. Include every residue.

\lead{The boundary at length five.}
For~$(5,1)$ the test with~$\lambda=7/8$ covers all twelve trees. If~$1-r_C=12/256$, we may only move probability \emph{to} the empty set in Section~\ref{sec:transfers}, so~$\lambda$ can be smaller than~$7/8$. On this boundary every singleton must still have probability greater than~$3/256$ at a negative minimum. The separate boundary test excludes such a minimum with~$Q_C>0.124914/q$ for all twelve trees. We divide the boundary calculation into~$1{,}728$ parts.

\subsection{Verification of the four-variable inequalities}\label{sec:cut-check}
\subsubsection*{The weighted moment bound}
We prove the last inequality of~\eqref{eq:remove-weight} on the intervals in Table~\ref{tab:moments}. Fix the left endpoint~$u_0$ of an interval. The quantity~$M_1$ is linear in~$\Psi$ and~$\sqrt{M_2}$ is a weighted norm. The function
\[
 \frac{q^{k-1}}2\bigl(M_1+\sqrt{M_0M_2}\bigr)-\tfrac78(1-u)
\]
is therefore convex in~$u$ for fixed~$\theta_k$ and convex in~$\theta_k$ for fixed~$u$, since~$\Psi$ is affine in each. It suffices to check the endpoints in each variable.

At length six the interval for the auxiliary row contains that for the ordinary row. For~$8\le k\le25$, we have~$3\le256u\le235$ and~$0\le\theta_k\le1/4$. Keeping~$\theta_k$ as a free parameter, we may replace~$k$ elsewhere by eight. Indeed, the nonnegative term involving the moments is proportional to~$q^{k-1}(26-k)$.

\begin{table}[!t]
\centering
\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{cclccc}
\toprule
$k$ & $\theta_k$ & Endpoints of~$256u$ &
 \multicolumn{3}{c}{Bounds at the two ends of each interval}\\
\cmidrule(lr){4-6}
 & & & First & Second & Third\\
\midrule
$6$ & $1$ & $37/4,\,128,\,815/4$ & $(9994,9586)$ & $(6905,9864)$ & ---\\
$7$ & $1/2$ & $6,\,192,\,220$ & $(8929,9350)$ & $(6258,9080)$ & ---\\
$8$--$25$ & $0$ & $3,\,192,\,224,\,235$ & $(7956,8135)$ & $(5547,8746)$ & $(6819,9678)$\\
$8$--$25$ & $1/4$ & $3,\,192,\,224,\,235$ & $(7926,8148)$ & $(5503,8692)$ & $(6773,9622)$\\
\bottomrule
\end{tabular}
\caption{Upper bounds in units of~$10^{-4}$ on the ratio of~$q^{k-1}(M_1+\sqrt{M_0M_2})/2$ to~$\tfrac78(1-u)$. Each pair uses the same~$u_0$, the left endpoint of the corresponding interval.}\label{tab:moments}
\end{table}

To compute the entries, let~$t_0=t(1-2u_0)$ and~$a_i=\E[\overline Q Z^i]$. Integration by parts gives
\[
 a_0 \EQ a+m\Phi(t_0),\quad a_1 \EQ m\phi(t_0),\qquad
 a_i \EQ (i-1)a_{i-2}+m(-t_0)^{i-1}\phi(t_0)\quad(2 \LE i \LE 4).
\]
Expand~$1,\Psi,\Psi^2$ and replace each~$Z^iG^j$ by~$a_i\E[G^j]$. We verified all twenty bounds by ball arithmetic. All entries are less than~$10{,}000$, as required.

\subsubsection*{Four coordinates and one ordinary integral}
The twenty ordinary rows have~$6\le k\le25$. There is one auxiliary row,~$(6,1)$. At lengths six and seven we use the interval~$[s,1-(k-1)s-\eta]$ for~$u$. At lengths eight through~$25$ we start with~$[3/256,241/256]$ and discard infeasible points using~\eqref{eq:domain}.

To verify~\eqref{eq:integral} we subdivide in the coordinates~$u,\sqrt y,z,P$. The explicit formulas for~$g,h$ and the increment variances are given in Appendix~\ref{app:increments}, and those for~$S_J,T',U',r,c'$ in Appendix~\ref{app:weight}. In particular,~\eqref{eq:coefficients} and~\eqref{eq:increments} give the path contribution to the variance before rescaling,
\[
   V(P) \EQ (1-w)^2\left[P+(1-\nu^2-P)\left(\frac{(P-A)^+}{\Delta-(P-A)^+}\right)^2\right].
\]
Before completing the square check~$D_0>0.015$. If~$S_J q^k$ is below the target we are done. Otherwise we use one of the two bounds below. Both use a grid of spacing~$1/N$ through~$\pm7$ only after verifying that~$0\le r<1$ and~$|\rho|<1$ for the parameters to be integrated.

\lead{Why the grid is accurate.} Let $X,E_1,\ldots,E_{k-1},E_k$ be independent standard normals. Consider the observations
\[
   \sqrt r\,X+\sqrt{1-r}\,E_i\quad(1 \LE i \LT k),\qquad
   \rho X+\sqrt{1-\rho^2}\,E_k .
\]
Each has marginal variance one. Given~$X$, they are independent and their threshold factors have product expectation equal to the integrand in \eqref{eq:integral}. Conversely, given the observations,~$X$ has conditional variance~$1/D_*$, where
\[
      D_* \EQ 1+\frac{(k-1)r}{1-r}+\frac{\rho^2}{1-\rho^2}.
\]
Weight the joint law of the observations by the product of their threshold factors. Mixing the conditional densities of~$X$ with these weights gives the integrand times the standard normal density. The weights in this mixture sum to at most one, so the modulus of its Fourier transform at~$\xi$ is at most $\exp(-2\pi^2\xi^2/D_*)$. Poisson summation bounds the infinite grid error by the sum over nonzero multiples of~$N$. Using~$j^2\ge j$ for~$j\ge1$ and bounding the omitted grid terms by the two normal tails, we obtain for~$N^2\ge D_*$ a total error of at most
\[
        2/(\exp(2\pi^2 N^2/D_*)-1)+2\Phi(-7) \LT 10^{-8}.
\]

\subsubsection*{Two ways to bound the expectation}
\lead{Separate endpoints.} Raise $T',U',c',r$ to upper endpoints, clipping correlations to~$[-1,1]$. Raise~$r$ to at least~$10^{-6}$. If~$c'\ge0$, raise~$r$ further to at least $(c')^2/0.99$. If~$c'<0$, raise~$c'$ to at least $-\sqrt{0.999r}$. Set~$r=1$ whenever the proposed value is at least~$0.999$.

The final thresholds and correlations are at least the original ones, and $(c')^2\le r$ ensures that the final correlation matrix is valid. Lemma~\ref{lem:comparison} therefore gives an upper bound even when the original matrix is singular. Only the upper endpoint of the result is used. When~$r=1$ the copies have a common factor $Q_i\in\{a,q\}$, so one pair calculation suffices by the identity
\[
             Q_i^{k-1} \EQ a^{k-1}+(q^{k-1}-a^{k-1})(Q_i-a)/m .
\]
Otherwise the adjusted parameters satisfy~$|\rho|<1$. Use the grid bound with $\rho=c'/\sqrt r$ and~$N\le170$. In particular, the adjustment for~$c'<0$ moves the case~$\rho=-1$ of Section~\ref{sec:integral} away from the singular boundary.

\lead{Keep linear terms.} Retain the dependence on the four coordinates throughout \eqref{eq:integral} as in Section~\ref{sec:arithmetic}. Check~$r<1$ and~$|\rho|<1$ over the entire box. Use~$N\le128$ with~$N^2$ at least the interval upper bound on~$D_*$. Add the linear coefficients before bounding their ranges. The grid integrates the value at each fixed point in the box, so no quadrature estimate for derivatives is needed.

If a test fails, try another bound or bisect. Both grid calculations add~$10^{-8}$ to the upper bound on the expectation \emph{before} multiplication by~$S_J$, giving an error allowance of $S_J\cdot10^{-8}$ in \eqref{eq:integral}.

\lead{Coverage.} For each of the~$21$ rows in Section~\ref{sec:multiplier} split the interval for~$u$ into~$64$ equal closed intervals. The~$1{,}344$ jobs verify~\eqref{eq:integral} with~$B=0.12495/q^\ell$. They visit~$47{,}007{,}764$ boxes and reach a maximum depth of~$54$. Both endpoints are always included.

\subsection{Correlation and regression estimates}\label{sec:regression}
Here are the details needed to review the interval tests on the short trees. In this section all covariances of truth indicators are unnormalized unless stated otherwise.

\subsubsection*{Bounds on an individual correlation}
Fix~$i\ne j$ and write~$p=p_i$,~$p'=p_j$ and $\sigma_p^2=p(1-p)$. At fixed~$p_{ij}$ the correlation decreases with each marginal for $p,p'\ge p_{ij}$, by differentiation. For a lower bound use the upper endpoints for~$p,p'$ and the lower endpoint for~$p_{ij}$.

For an upper bound use the lower marginals, each raised to at least~$p_{ij}+s$. This bound increases up to the upper endpoint of~$p_{ij}$ provided either $p_{ij}+s\le1/2$ throughout or one marginal never has to be raised. Indeed with both raised the correlation is $1-s/[(p_{ij}+s)(1-p_{ij}-s)]$. With only~$p=p_{ij}+s$ raised, the derivative has the sign of $p(1-p')+(1-2p)s\ge0$, since~$p'\le1-s$.

Another bound uses the expression $p_{ij}-pp'=A-(p-v)(p'-v)$ with~$v=1/(k-1)$. By Section~\ref{sec:short-check} the term~$A$ does not depend on~$p,p'$. Use an upper bound on~$A$ and evaluate the resulting correlation at the four marginal corners. The maximum of these four values and zero is an upper bound. This works because the numerator is affine in either marginal and the denominator is concave in it.

\subsubsection*{Singletons survive conditioning}
The conditional Gaussian covariances are exactly the covariances of the residuals after linear prediction of the truth indicators from the pinned indicators. This follows from the common covariance matrix. At every unpinned singleton all predictors have the same values, since the pinned indicators are zero. With two free positions, either residual therefore has variance at least~$s/2$, using values a unit apart on the two atoms. Its standard deviation is at most~$1/2$.

Let~$r$ be the residual correlation of two such positions. The difference of the standardized residuals changes by at least four between their two singleton atoms. Thus $2(1-r)\ge8s$. With a third free position the sum of the standardized residuals is larger by at least two at each of the first two atoms than at the third. The three squares sum to at least~$8/3$, after any translation. Thus~$2(1+r)\ge8s/3$. These bounds also apply before any conditioning.

\subsubsection*{Conditioning on a pair without losing precision}
To compute~$W_{ij}$ first subtract a fixed linear prediction on~$i,j$ from each remaining centered indicator. Then project off the remaining components along the two orthonormal directions
\[
             (Z_i+Z_j)/\sqrt{2(1+r)},\qquad
             (Z_i-Z_j)/\sqrt{2(1-r)},\qquad r \EQ R_{ij}.
\]
Adjust the physical thresholds~$\sigma_l t_l$ by the same two operations at the pinned values. Divide by the residual standard deviations. A poor initial prediction costs only precision.

For fixed linear forms~$U,V$ in truth indicators take~$u,v$ to be their means at a fixed center. Use
\[
 \operatorname{Cov}(U,V) \EQ \E[(U-u)(V-v)]-(\E[U]-u)(\E[V]-v).
\]
The first term is affine in the free coordinates. Indeed for any function~$h$ on the atoms, summing~$\mu_C(A)h(A)$ over the nodes and the empty set gives
\[
  \E[h(S)] \EQ (1-r_C)h(\varnothing)+
       \sum_{A}p_A\left(h(A)-\sum_{B\ {\rm child\ of}\ A}h(B)\right).
\]
Apply this to $h=(U-u)(V-v)$ and substitute the expression for~$p_R$ from Section~\ref{sec:short-check}. Only the product of the changes in the means costs a second-order error. Section~\ref{sec:arithmetic} gives the arithmetic.

\subsection{Arithmetic and error bounds}\label{sec:arithmetic}
\lead{Ball arithmetic.}
For the two pair bounds in Section~\ref{sec:pairs}, the moment bounds in Table~\ref{tab:moments} and the preparation of the numerical tables we used Arb~\cite{Joh17}, the ball arithmetic component of FLINT~3.6.0~\cite{FLINT26}, through \href{https://python-flint.readthedocs.io/en/stable/}{python-flint~0.9.0}. A real ball with midpoint~$x$ and radius~$r$ represents the interval~$[x-r,x+r]$.

\lead{The tree and cut calculations.}
For the recursive searches over trees and cuts we used the binary64 (double-precision) format of IEEE~754-2019~\cite{IEEE19} for the interval endpoints. We assume gradual underflow and correct rounding of each elementary operation, including square root, to the nearest representable value, with ties to even. We also assume that the compiler preserves the indicated order of operations and does not combine a multiplication and an addition into a single rounded operation. For each computed endpoint~$z$ we round outwards to
$z\pm(2^{-52}|z|+10^{-290})$. Each adjusted result is at least one representable number away from~$z$, covering rounding including underflow. Only finite endpoint arithmetic is intended. Failed denominator and definiteness tests can return vacuous bounds or trigger subdivision.

\lead{Scalar functions.} Using Arb with 120 bits of precision, we checked that every tabulated function value, Gauss--Legendre node and weight differs from its stored value by at most~$10^{-15}$. For $H,\phi,\exp,\arcsin$ use cubic interpolation at four consecutive multiples of~$1/1024$ about the central cell. Fourth derivatives of~$H$ and~$\phi$ are bounded by 3 by Fourier inversion, using $\E[|Z|^3]<2,\E[Z^4]=3$ for a standard normal~$Z$. For~$\exp$ use 3 through~$1+2/1024$, for~$\arcsin$ use 50 through~$0.502$. The product of distances to the four nodes is at most~$1024^{-4}$, so multiply these derivatives by $1024^{-4}/24$.

On scaling to~$0\le t\le1$, the sum of absolute interpolation weights is below 3 and at most 15 roundings enter a term. Table and evaluation errors together are below~$10^{-13}$. Use symmetry and constant tails past nine for~$H,\phi$. For~$x>1/2$ use $\arcsin x=\pi/2-2\arcsin\sqrt{(1-x)/2}$ with exact subtraction. The respective total allowances are $4\cdot10^{-12}$ for the first three functions and $2\cdot10^{-11}$ for arcsine.

\lead{The exact affine part in Section~\ref{sec:regression}.} For the covariance of two linear forms we choose the center coordinates to be multiples of~$2^{-12}$ in~$[0,1]$. The coefficient vectors of~$U,V$ have entries in~$2^{-6}\mathbb Z$ with~$\ell_1$ norms at most 3 and 66. For the two variables on which we condition, we approximate the reciprocals of their standard deviations by positive multiples of~$1/16$ bounded by~$33$. After multiplication by~$k-1$, every term of the tangent at the center is a multiple of~$2^{-36}$. Each product of means or subtree sums has size at most $3\cdot66=198$. Summing absolute products over disjoint children obeys the same bound. The constant and each coefficient are thus below $16\cdot198$ in absolute value, so even ten terms sum to less than~$2^{17}$. Thus the center is exact. The radius is a sum of at most nine nonnegative products inflated by $1+10^{-14}$ for fewer than 20 roundings. The product error uses intervals.

\lead{The four-variable calculation.} Write $A=A_0+\sum c_i x_i+E$ with~$|x_i|\le1$ and interval entries throughout. Multiplication retains constant and linear terms and bounds the rest by interval multiplication. For a smooth function use the tangent at~$A_0$ and an interval Taylor remainder of order two, including for~$H^{k-1}$. For reciprocal and square root use the exact tangent remainders, with~$d=A-A_0$,
\[
       d^2/(A_0^2 A),\qquad -d^2/(2\sqrt{A_0}(\sqrt{A_0}+\sqrt A)^2).
\]
On~$l\le0\le h$ enclose the positive part between~$hA/(h-l)$ and $h(A-l)/(h-l)$.

\subsection{Coverage of the computation}\label{sec:coverage}
We divide the calculation for three, four and five literals into~$8$,~$258$ and~$2{,}168$ parts, respectively. For the remaining lengths, the~$21$ rows each give~$64$ intervals for the largest marginal. This gives~$2{,}434$ parts for the short trees and~$1{,}344$ for the cuts.

To check coverage we account for every initial box and every part of each subdivision. For instance, a search starting with one box and making~$b$ bisections must visit~$2b+1$ boxes, of which~$b+1$ are terminal. When a search is divided at depth~$18$ as in Section~\ref{sec:short-check}, we count each surviving box at that depth in exactly one part. All~$3{,}778$ parts finished with no unresolved boxes. The searches made~$6{,}387{,}835{,}272$ box visits, counting repeated visits above the splitting depth. The counts check coverage. The bounds on the terminal boxes establish the inequalities.

\subsection{The \texorpdfstring{$7/8$}{7/8} bound}\label{sec:basic-bound}
\begin{proof}[Proof of \eqref{eq:failure}]
Suppose a row fails and apply Proposition~\ref{prop:reduction}. Section~\ref{sec:pairs} proves both rows at length two. Thus a shortest counterexample yields a negative minimum of~$D_{k,\ell}$ at a laminar distribution with~$3\le k\le25$.

For~$3\le k\le5$ such a minimum satisfies~\eqref{eq:transfer}. The checks of Section~\ref{sec:short-check} and Lemma~\ref{lem:cube} exclude all such minima. For~$6\le k\le25$ the checks of Section~\ref{sec:cut-check} establish the inequalities of Section~\ref{sec:multiplier}, again giving a contradiction. Hence all the rows hold.

Take~$\ell=0$ for~$2\le k\le25$. Section~\ref{sec:trees} already proves~\eqref{eq:failure} for~$k\ge26$.
\end{proof}

\subsection{The improvement for clauses of length other than three}\label{sec:margin}
The example in Section~\ref{sec:triple} shows that the bound is tight at length three. At every other length we gain~$\eps_0=1/20\,000$ from the same estimates.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:local}]
For $2\le k\le25$ replace the constant term~$B_\ell=1/(8q^\ell)$ in~\eqref{eq:shift} by
\[
 \widehat B_{k,\ell} \EQ
 \begin{cases}
   1/8 &\text{if }(k,\ell) \EQ (3,0),\\
   (1/8-\eps_0)/q^\ell &\text{otherwise}.
 \end{cases}
\]
Keep the thresholds~$\eta_{k,\ell}$ and the deletion steps unchanged. They give the same cutoffs~$s_{k,\ell}$.

\lead{Pairs and clauses handled without deletion.}
For pairs and for cuts in Sections~\ref{sec:pairs} and~\ref{sec:cut-check} the target is~$0.12495/q^\ell=\widehat B_{k,\ell}$. Section~\ref{sec:short-check} uses~$1/8$ for the ordinary triple and~$0.124914/q^\ell$ otherwise. Each target is at most~$\widehat B_{k,\ell}$. Lemma~\ref{lem:cube} concerns~$r_C=1$, impossible at a shifted triple minimum since~$r_C\le1-\eta<1$. Changing the constant in~$D_{k,\ell}$ preserves the transfer conditions. In Section~\ref{sec:long} take~$B=\widehat B_{k,\ell}$.

\lead{Deletion.}
If~$\ell'=\ell+1$, then~$s=\eta'-\eta$ and~$q\widehat B_{k-1,\ell+1}=(1/8-\eps_0)/q^\ell\le\widehat B_{k,\ell}$. If~$\ell'=\ell$, the calculation in Lemma~\ref{lem:delete} using~$q^\ell(12+\ell)\le12$ gives
\[
 q\left(B_\ell+\tfrac78\cdot\frac{12+\ell}{1024}\right)
   \LE \frac{1/8-1/6656}{q^\ell} \LT \widehat B_{k,\ell}.
\]
Thus even the ordinary triple bound suffices in the step from four literals to three. The rest of Proposition~\ref{prop:reduction} is unchanged.

For~$k\le25$ take~$\ell=0$. For~$k\ge26$ use~$Q_C\le q^{26}<0.1248<1/8-\eps_0$. This proves the theorem.
\end{proof}

\setlength{\parskip}{5pt plus 1pt minus 1pt}
\section{A polynomial-time implementation}\label{sec:bits}
There are two issues in passing from the local theorem to an algorithm. First, we need to optimize a relaxation to high accuracy. Second, the local inequality is tight on triples, so even a very small rounding error could in principle reduce the ratio. We give the details of both steps.

\subsection{A smaller relaxation}\label{sec:smaller}
The truncated relaxation of Section~\ref{S-SDP} already has polynomial size, since~$2^{25}$ is a constant. We can in fact dispense with the local distributions altogether. The key is that, to bound~$Q_C$ from above, we may increase the pair probabilities while keeping the singleton marginals fixed.

For each clause of length at most~$25$ use the signed vectors of its literals, put~$p_i=(1-b_i)/2$ and impose
\[
 \max(0,p_i+p_j-1) \LE p_{ij} \EQ \frac{1-b_i-b_j+\bv_i\cdot\bv_j}{4}
 \LE \min(p_i,p_j).
\]
We impose~$0\le r_C\le1$ and, for every spanning tree~$T$ on the~$k$ positions of~$C$,
\[
 r_C \LE \sum_{i=1}^k p_i-\sum_{ij\in T}p_{ij}.
\]
We keep the Gram matrix constraints and set~$r_C=1$ for longer clauses. For a true set~$S$ the number of its vertices minus the number of its induced tree edges is the number of components of the induced forest, at least~$\ind\{S\ne\varnothing\}$. Taking expectations gives the spanning-tree upper bound for a union of events~\cite{Hunter76}. Deng~\cite[Section~3.1, (16)]{Deng26} uses the same spanning-tree inequalities for clauses of all lengths. We need them only up to length~$25$. Separation amounts to finding a maximum weight spanning tree with edge weights~$p_{ij}$. The converse construction below is related to sharp union bounds for prescribed lower bounds on intersections~\cite{BSTV14}.

\begin{lemma}\label{lem:small}
Theorem~\ref{thm:local} holds for every feasible solution of the smaller relaxation.
\end{lemma}
\begin{proof}
Fix a clause of length at most~$25$. Increase~$r_C$ to the largest value allowed by these constraints. Take a maximum weight spanning tree~$T$. For~$0<h\le1$ retain vertices~$i$ with~$p_i\ge h$ and edges~$ij\in T$ with~$p_{ij}\ge h$. Give the vertex set of each resulting component weight~$dh$. Integrating gives total weight
\[
  L \EQ \sum_{i=1}^k p_i-\sum_{ij\in T}p_{ij}
\]
on nonempty sets and total weight~$p_i$ on sets containing vertex~$i$. The sets containing both~$i$ and~$j$ have total weight at least~$p_{ij}$, since every edge on the tree path from~$i$ to~$j$ has weight at least~$p_{ij}$ by the exchange property of a maximum weight tree.

We need the total weight on nonempty sets to be~$\min(1,L)$. If~$L>1$, merge all components at each level~$h$ below a cutoff into one set at that level. As the cutoff increases, this weight varies continuously from~$L$ to $\max_i p_i\le1$. Merging preserves the marginals and can only increase the weight of sets containing any given pair. Stop at the required total and assign the remaining probability to the empty set. The resulting distribution has the prescribed marginals and dominates the given pair probabilities. Both correlation matrices are positive semidefinite. By Lemma~\ref{lem:comparison}, the probability that the clause is unsatisfied after rounding can only increase under this replacement. Applying the local theorem to the resulting one-clause instance proves the lemma.
\end{proof}

\lead{Relation to the cut polytope.}
In cut coordinates~$d_{ij}=(1-\bv_i\cdot\bv_j)/2$ we have
\[
 p_i \EQ d_{0i},\qquad p_{ij} \EQ (d_{0i}+d_{0j}-d_{ij})/2.
\]
An assignment gives the cut separating the true literals from~$0$ and the false literals. Thus the singleton and pair marginals realizable by one distribution correspond exactly to the cut polytope on~$\{0,1,\ldots,k\}$. The four bounds on~$p_{ij}$ are the triangle inequalities on~$\{0,i,j\}$, including~$d_{0i}+d_{0j}+d_{ij}\le2$. Adjoin to each cut the indicator that its true set is nonempty. The tree inequalities are valid for this enlarged polytope and take the form
\[
 2r_C \LE \sum_{ij\in T}d_{ij}+\sum_{i=1}^k(2-\deg_T(i))d_{0i}.
\]
In particular, a path gives the sum of the edge lengths of the cycle obtained by joining its two ends to~$0$.

\lead{Comparison with MAX 4-SAT.}
Besides triangle and pentagonal inequalities on signed vectors, the relaxation of Halperin and Zwick~\cite[Section~2]{HZ01} includes upper bounds on each clause value. For~$k=2,3$ these agree with the tree bounds. For~$k=4$, apart from~$r_C\le1$, there are~$22$ inequalities. Their twelve cycles through~$0$ yield the twelve paths on the four literals after deleting~$0$. Four more inequalities give the four stars. The other six, one for each pair~$A=\{i,j\}$ of literals, are
\[
 r_C \LE \sum_{h=1}^4 p_h-\sum_{a\in A,\,b\notin A}p_{ab}+p_{ij},
\]
where~$a,b$ range over the four positions. These bounds can increase with~$p_{ij}$. The sixteen tree bounds used in Lemma~\ref{lem:small} are nonincreasing in every pair probability.

Even when the marginals come from a distribution, the six additional bounds can matter. Give probability~$1/5$ each to~$\varnothing$ and the four edges of the cycle~$1,2,3,4,1$. Then~$p_i=2/5$, adjacent pairs have probability~$1/5$, and opposite pairs have probability zero. The trees allow~$r_C=1$, whereas the bound for~$A=\{1,3\}$ gives~$r_C\le4/5$.

\subsection{Precision and the expected objective}\label{sec:precision}
Karloff and Zwick~\cite[Section~3]{KZ97} compensate for numerical error by trying both values of a variable occurring with both signs. Each choice satisfies some clauses outright. Here fixing one variable can leave a unit clause. We solve the relaxation once and compare the rounded solution with an independent uniform assignment. Even its small chance of being optimal suffices, since exponentially small error requires only polynomially many bits.
\begin{proof}[Proof of Theorem~\ref{thm:main}]
If all weights vanish the claim is immediate. Otherwise normalize their sum to one. Put~$N=|V|$, $\kappa=2^{-N-5}$ and~$B=\frac78\OPT(I)+\eps_0 W_{\ne3}(I)$. We first obtain expected value at least~$B-\kappa$.

In the smaller relaxation, the identity Gram matrix and~$r_C=1/2$ for short clauses are the center of an interior ball of radius~$r=1/(16(N+1))$ in the free coordinates. The pair entries are~$1/4$, and the tree upper bound is~$(k+1)/4$ for a clause of length~$k$. Perturbing each free entry by at most the radius changes a marginal by at most half that radius and a pair entry by at most three quarters of it. The displayed constraints retain slack, and diagonal dominance guarantees positive definiteness. All~$O(N^2+|\cC|)$ free coordinates lie in~$[-1,1]$. Rational separation for positive semidefiniteness and the tree constraints permits weak optimization by the ellipsoid method~\cite{GLS}. In particular, one can obtain a feasible point within~$\kappa/4$ of the optimum. If the computed point is within~$\sigma$ of the feasible set, mixing it with the center in proportion~$\sigma/(r+\sigma)$ restores feasibility by convexity. The required precision has polynomial bit length.

Mix the feasible solution with a further~$\kappa/8$ of the center. This costs at most~$\kappa/8$ in objective value and the resulting Gram matrix is at least $(\kappa/8)I$ in the positive semidefinite order. Its Schur complement~$B_0$ after projection off~$\bv_0$ has the same lower bound, as is seen by minimizing the quadratic form over the coordinate of~$\bv_0$.

For an explicit factorization, compute $B_0=L D L^\top$ by rational elimination, with~$L$ unit lower triangular and~$D$ positive diagonal. The entries have polynomial bit length by the formulas for elimination in terms of minors. Normalizing the rows of~$L\sqrt D$ gives a triangular factor of the desired correlation matrix. Each normalized entry has the sign of~$L_{ij}$ and squared magnitude
\[
                       L_{ij}^2D_{jj}/(B_0)_{ii} \IN [0,1].
\]
Computing the square root to within~$2^{-M}$ gives the entry to the same accuracy.

We couple the bit implementation to exact sampling. In the Box--Muller transform replace each independent uniform number by the midpoint of its dyadic interval of length~$2^{-6M}$. Except on an event of probability at most $O(N2^{-2M})$, all radial uniforms exceed~$2^{-2M}$. On the complementary event their logarithms change by $O(2^{-4M})$. The inequality $|\sqrt a-\sqrt b|\le\sqrt{|a-b|}$ then bounds the error in each radius by $O(2^{-2M})$. Each radius is~$O(\sqrt M)$ and each angular error is $O(2^{-6M})$. Using~$O(M)$ bits for elementary function evaluation, with guard bits, bounds the errors in all scores and thresholds by $\mathrm{poly}(M,N)2^{-M}$.

A decision can change only within this error of a threshold. The standard normal marginal densities are bounded, and each independent flip can be coupled to an exact flip by comparing a fresh dyadic midpoint with~$1/13$. This costs at most~$2^{-6M}$ in probability per variable. Since the score of an assignment is in~$[0,1]$, a union bound makes the expected loss at most~$\kappa/2$ for~$M$ a sufficiently large multiple of $N+\log(N+1)$. Lemma~\ref{lem:small} now gives the claimed bound~$B-\kappa$.

Finally draw an independent uniform assignment and return the better of the two, comparing weights exactly. The new assignment is optimal with probability at least~$2^{-N}$. Averaging gives~$\OPT(I)\ge3/4$, so~$\OPT(I)-B\ge3/32-\eps_0>1/32$. Thus the expected weight is at least
\[
 (1-2^{-N})(B-\kappa)+2^{-N}\OPT(I) \GE B.
\]
Undo the normalization and restore the weight of all tautologies.
\end{proof}

\subsection{General MAX SAT}\label{sec:general}
What happens if we allow unit clauses and no longer insist on a ratio of~$7/8$ on triples? Deng~\cite[Section~3.2]{Deng26} chooses among three rounding rules, one independent and two based on random hyperplanes. We first combine our Gaussian rounding with an independent rounding of Goemans and Williamson~\cite[Section~5]{GW94}. We then describe two improvements obtained in separate work. Modifying the independent rule gives~$0.8601$. Changing the Gaussian rule itself gives~$0.8708$.

\begin{corollary}\label{cor:general}
There is a randomized polynomial-time~$0.8555849$-approximation algorithm for weighted MAX SAT with clauses of arbitrary lengths.
\end{corollary}

\begin{proof}
In the relaxation of Section~\ref{sec:smaller}, give a unit clause the marginal~$p$ of its literal as its value. For clauses of length at least~$26$ replace~$r_C=1$ by
\[
            0 \LE r_C \LE \min\Big\{1,\sum_{i\in C}p_i\Big\}.
\]
The upper bound holds for all shorter clauses as well. By Lemma~\ref{lem:small}, our Gaussian rounding still satisfies each nonunit clause with probability at least~$(7/8)r_C$. For a single literal with marginal~$p$ the probability of rounding to true is
\[
 F(p) \EQ \frac{1}{13} + m\Phi\!\left(m\sqrt{2/\pi}\,(2p-1)e^{3(2p-1)^2/4}\right),
 \qquad m \EQ \frac{11}{13}.
\]
Thus~$F(p)=(1-f(1-2p))/2$ in the notation of Section~\ref{sec:transfers}.

With probability~$\lambda$ use the independent rule. Set each variable to true independently with probability
\[
       G(p) \EQ
       \begin{cases}
       1-4^{-p}, & p\le 1/2,\\
       4^{p-1},  & p\ge 1/2 .
       \end{cases}
\]
With probability~$1-\lambda$ use the Gaussian rounding. We choose the rounding rule once for the entire assignment. Since~$G(1-p)=1-G(p)$, the same formula applies to negated literals. As~$4^{-p}+4^{p-1}\ge1$, the independent rounding satisfies each clause with probability at least
\[
             1-4^{-\sum_{i\in C}p_i} \GE 1-4^{-r_C} \GE \tfrac34 r_C .
\]
The ratio on nonunits is therefore at least~$(1-\lambda)(7/8)+\lambda(3/4)=(7-\lambda)/8$. For a unit with marginal~$p$, the probability of satisfaction is
\[
          H_\lambda(p) \EQ (1-\lambda)F(p)+\lambda G(p).
\]
For unit clauses we bound~$H_\lambda(p)/p$ at a common value of~$p$ for both rules. Combining their separate worst-case ratios would give a weaker result.

For each row of Table~\ref{tab:general} we prove~$H_\lambda(p)\ge cp$ using the point~$s$ in the last column.

\begin{table}[!t]
\centering
\begin{tabular}{@{}cccc@{}}
\toprule
$\lambda$ & $c$ & $(7-\lambda)/8$ & $s$\\
\midrule
$0$          & $0.83837$   & $7/8$       & $0.81836$\\
$7/45$       & $77/90$     & $77/90$     & $0.80862$\\
$0.1553208$  & $0.8555849$ & $0.8555849$ & $0.808643566$\\
\bottomrule
\end{tabular}
\caption{The probability~$\lambda$ of choosing the independent rule, the guaranteed ratios on units and nonunits, and the point of tangency~$s$ for the unit estimate.}\label{tab:general}
\end{table}

In the first row the rounding rule is unchanged. Its unit ratio is at least~$0.83837$, while the guarantee for each nonunit is still~$7/8$. The second row gives the common ratio~$77/90$, and the third gives the stated result.

\lead{A tangent bound for unit clauses.}
For~$p\le1/2$ we have~$G(p)\ge p$ by concavity. Also~$F(p)\ge p$, since the normal density is bounded by~$1/\sqrt{2\pi}$ and~$(2m^2/\pi)e^{3/4}<1$. For~$p\ge1/2$ put~$y=(2p-1)^2$. Then
\[
 F'(p) \EQ \frac{2m^2}{\pi}\left(1+\frac32y\right)
             \exp\!\left(\frac34y-\frac{m^2}{\pi}ye^{3y/2}\right).
\]
The logarithmic derivative of this expression with respect to~$y$ is
\[
        \frac34+\frac{3}{2+3y}
              -\frac{m^2}{\pi}\big(1+\tfrac32y\big)e^{3y/2}.
\]
It is decreasing, positive at~$y=0.64$ and negative at~$y=1$. Thus~$F'$ first increases and then decreases on~$[1/2,1]$, and~$F$ is convex on~$[1/2,0.9]$.

We give a test that also applies to the modified rule below. On an interval~$[a,b]\subseteq[1/2,1]$ on which~$G$ is convex, replace only~$G$ by its tangent at~$s\in(a,b)$, where~$s\le0.9$. This gives
\[
 H_\lambda(p) \GE L_s(p) \DEQ (1-\lambda)F(p)
                  +\lambda\big(G(s)+(p-s)G'(s)\big).
\]
It suffices to check
\begin{equation}\label{eq:unit-tangent}
 L_s'(s) \GT c,\qquad L_s(s)-sL_s'(s) \GT 0,\qquad L_s(b) \GT cb.
\end{equation}
Indeed, on~$[a,s]$ the tangent to~$L_s$ at~$s$ lies below~$L_s$ and above~$cp$. On~$[s,b]$ the derivative of~$L_s(p)-cp$ starts positive and can change sign only once. Hence~$L_s(p)-cp$ attains its minimum at an endpoint. For each row of Table~\ref{tab:general}, the three inequalities hold with~$[a,b]=[1/2,1]$. We checked them using Taylor bounds with rational coefficients.

The precision argument of Section~\ref{sec:precision} applies with the following changes. Use~$r_C=1/2$ at the interior point also for long clauses. Units contribute a linear term to the objective and require no additional variables. Approximate the branch choice and the independent probabilities to the same precision as the flips. Assume the total weight is positive and normalize it to one. Then~$\OPT(I)\ge1/2$, so the difference between~$\OPT(I)$ and~$0.8555849\,\OPT(I)$ exceeds~$1/32$. As before, comparing with one independent uniform assignment compensates for the numerical error.
\end{proof}

\subsubsection*{A modified mixture giving a ratio of 0.8601}

Choose the independent rule with probability~$1/5$ and our Gaussian rule with probability~$4/5$, again making a single choice for the whole assignment. To help long clauses whose literals all have small marginals, replace~$G$ by~$\widetilde G$, where
\[
 e(p) \EQ \max\left\{p,\frac1{10}+\frac38p\right\},\qquad
 \widetilde G(p) \EQ 1-4^{-e(p)}\quad (0\le p\le1/2),\qquad
 \widetilde G(1-p) \EQ 1-\widetilde G(p).
\]
This raises the probability of rounding a literal to true for~$p<0.16$, lowers it for~$p>0.84$, and leaves it unchanged in between.

\lead{Unit clauses.}
For~$p\le1/2$ we still have~$\widetilde G(p)\ge G(p)\ge p$. On the other half,~$\widetilde G$ is convex on each of~$[1/2,0.84]$ and~$[0.84,1]$. Applying~\eqref{eq:unit-tangent} separately on these intervals with~$s=0.8056$ and~$s=0.88606$, respectively, gives
\[
           \frac45 F(p)+\frac15\widetilde G(p) \GE 0.8601\,p.
\]
Taking~$s=0.88606186705$ on the second interval gives~$0.8601098577$ in place of~$0.8601$. At~$p=0.88606186705$ the ratio is strictly less than~$0.86011$.

\lead{Nonunit clauses.}
Combining the separate guarantees of~$7/8$ and~$3/4$ gives only~$0.85$. We get more by evaluating both rules on the same local distribution. Write~$Q_C^{\rm ind}$ for the probability that~$C$ is unsatisfied under the modified independent rounding. The joint estimate is
\begin{equation}\label{eq:general-joint}
 Q_C^{\rm ind} \EQ \prod_{i=1}^k(1-\widetilde G(p_i)),\qquad
 \frac45 Q_C+\frac15 Q_C^{\rm ind} \LE 1-0.86011\,r_C .
\end{equation}
For example, suppose a pair has~$p_1=p_2=1/2$ and~$r_C=1$. The independent rule satisfies it with probability exactly~$3/4$. But the two Gaussian scores are opposites, so the clause is unsatisfied after the flips with probability only~$(1/13)(12/13)$.

By Lemma~\ref{lem:small}, a sufficient condition for~\eqref{eq:general-joint} is~$1-Q_C^{\rm ind}\ge 0.80055\,r_C$, since
\[
          \frac45\cdot\frac78+\frac15\cdot0.80055 \EQ 0.86011.
\]
This holds if some~$p_i\ge0.84$, as~$\widetilde G(0.84)=4^{-0.16}>0.80055$. Otherwise~$1-\widetilde G(p_i)\le4^{-e(p_i)}$ for all~$i$, by the same estimate as for~$G$. Thus for~$k\ge8$,
\[
 1-Q_C^{\rm ind} \GE 1-4^{-\sum_i e(p_i)}
     \GE 1-4^{-4/5-3r_C/8} \GE 0.80055\,r_C.
\]
The second inequality uses~$\sum_i p_i\ge r_C$ and the last follows by concavity and the two endpoints~$r_C=0,1$.

Only lengths two through seven require further checks. The construction in Lemma~\ref{lem:small} and uncrossing preserve the marginals, so neither changes~$Q_C^{\rm ind}$. At lengths three and four we again enumerate the tree shapes. At lengths five and six it helps to retain negative correlations between the Gaussian residuals. We will give the computer-assisted proof of~\eqref{eq:general-joint} for these lengths separately. Summing with the clause weights and applying the precision argument above gives the ratio~$0.8601$.

\subsubsection*{A single Gaussian rounding rule giving a ratio of 0.8708}
In separate work we obtain a randomized polynomial-time~$0.8708$-approximation algorithm for general weighted MAX SAT. It uses the same projected Gaussian scores as in Section~\ref{sec:rounding}. We change the threshold and the flip probability and make one further adjustment for literals with very small marginals.

Why change the threshold? For a flip probability~$a<1/2$, the example in Section~\ref{sec:triple} forces any differentiable odd threshold guaranteeing~$7/8$ on triples to have slope~$(1-2a)\sqrt{2/\pi}$ at the origin. A smaller common ratio allows a steeper threshold, which favors the more likely value of a variable and helps on unit clauses. We use
\[
 \widehat t(b) \EQ 0.846\,b\exp(0.690\,b^2),\qquad
 \widehat a \EQ 0.094,\qquad p_0 \EQ \frac{31}{2048}.
\]
Since~$\widehat t'(0)=0.846>(1-2\widehat a)\sqrt{2/\pi}$, the perturbed triples of Section~\ref{sec:triple} with sufficiently small positive~$x$ have satisfaction probability strictly below~$7/8$.

Complement variables if necessary so that each variable~$x$ has true marginal~$p_x\le1/2$. Use a single Gaussian vector as before. For each variable with~$p_x\ge p_0$, first set
\[
                  A(x) \EQ \ind\{Z_x>\widehat t(1-2p_x)\}.
\]
For~$p_x<p_0$, use this test at~$p_0$ with probability~$p_x/p_0$ and set~$A(x)=0$ otherwise. In particular, if~$p_x=0$, we set~$A(x)=0$ without consulting the Gaussian score. Finally flip each bit with probability~$\widehat a$ and undo the initial complementations. All coin tosses are mutually independent and independent of the Gaussian vector.

\lead{Why adjust the rule near the endpoints?}
Without the adjustment, the probability of satisfying a unit clause with marginal~$p$ would be
\[
 \widehat F(p) \EQ \widehat a+(1-2\widehat a)\Phi\big(\widehat t(2p-1)\big).
\]
At~$p=1$ this gives only~$\widehat F(1)\approx0.8687843$, below our target. The adjustment replaces~$\widehat F$ on~$[0,p_0]$ by the line segment joining~$(0,\widehat a)$ to~$(p_0,\widehat F(p_0))$ and changes it symmetrically on~$[1-p_0,1]$. At~$p=1$ the probability is now~$0.906$. The minimum ratio of the adjusted probability to~$p$ is approximately~$0.87085755$, attained near~$p=0.81372$.

\lead{The common guarantee.}
We retain local distributions through length~$20$ and give longer clauses full credit. For every feasible solution of this relaxation and every clause~$C$ we obtain
\[
           \Pr[\text{the new rounding satisfies }C] \GE 0.8708\,r_C .
\]
For~$k\ge21$ the independent flips alone suffice, since~$0.906^{21}<1-0.8708$. For shorter clauses we again use uncrossing, deletion of literals and Gaussian comparison on trees, with new estimates for the modified rule. We will give the computer-assisted proof separately.

Giving full credit to long clauses can only increase the SDP optimum. Summing the bound with the clause weights therefore gives~$\alpha_K\ge0.8708$ for every nonempty set of clause lengths~$K$. Since enlarging~$K$ can only decrease~$\alpha_K$, the upper bound of~\cite[Section~4]{BHPZ26} gives
\[
          0.8708 \LE \alpha_{\{1,2,\ldots\}} \LE \alpha_5
                 \LE \alpha_{\{1,3,4,5\}} \LE 0.87418758 .
\]

\section{Provenance}\label{sec:provenance}

We use \emph{Communicated by} because AI systems played a substantial role in obtaining the results and writing the paper. This account is preliminary.

\lead{Mathematical development.}
Our goal was to use a single threshold function for all variables and to analyze long clauses without enumerating tree shapes. We used AI systems to explore rounding functions and develop the proofs, including the reduction to trees, the Gaussian comparison arguments and the recursive bounds on Gaussian probabilities. We also used these systems to design and implement the numerical checks.

\lead{Preparation of the manuscript.}
We selected the results to include and provided research notes and verification programs. OpenAI Codex wrote almost all of the first draft, including the proofs. Over many rounds of revision we suggested changes to the arguments, notation and exposition. We asked Codex to follow the notation of~\cite{BHPZ26} and explain the connection between the papers. The extension to general MAX SAT in Section~\ref{sec:general} grew out of our discussion of Deng's paper~\cite{Deng26}.

\lead{Status of the review.}
Codex checked all~$28$ deletion steps for both guarantees, both pair bounds, the scalar estimates and the numerical tables. It also checked the coverage and subdivision counts for the~$3{,}778$ parts of the computation in Section~\ref{sec:coverage}. A separate run of the~$308$ parts corresponding to ordinary bounds at lengths three through five gave identical subdivision counts.

For general MAX SAT, Codex reran the checks at lengths two through seven for the~$0.8601$-approximation. For the~$0.8708$-approximation, it checked the recorded coverage and subdivision counts for all~$138$ initial regions at lengths three through eight. It also reran the scalar and Fourier estimates and the complete checks at lengths three and eight.

We have yet to complete our review of the mathematical arguments, the numerical error bounds and the implementation. We plan to release the verification code with a later, more stable version of the paper.

\clearpage
\appendix
\section{Gaussian derivatives and comparison}\label{app:gaussian}
\setlength{\parskip}{3pt}
\setlength{\abovedisplayskip}{5pt}
\setlength{\belowdisplayskip}{5pt}

Let $\bZ\sim\N(0,R)$ with~$R$ a positive definite correlation matrix. Write~$\phi_R$ for its density and~$\Phi_R(\bt)=\Pr[Z_h\le t_h\text{ for all }h]$. Vary~$R_{ij}$ and~$R_{ji}$ together.

\begin{lemma}[Plackett's formula~\cite{P54}]\label{lem:plackett}
For~$i\ne j$,
\[
 \frac{\partial\Phi_R(\bt)}{\partial R_{ij}}
 \EQ \phi_2(t_i,t_j;R_{ij})\,
 \Pr[Z_h\le t_h\text{ for all }h\ne i,j\mid Z_i=t_i,Z_j=t_j].
\]
\end{lemma}
\begin{proof}
Differentiating the Gaussian density gives
\[
 \frac{\partial\phi_R(z)}{\partial R_{ij}}
 \EQ \big((R^{-1}z)_i(R^{-1}z)_j-(R^{-1})_{ij}\big)\phi_R(z)
 \EQ \frac{\partial^2\phi_R(z)}{\partial z_i\,\partial z_j}.
\]
The two symmetric entries contribute equally to the first derivative. Locally in~$R$ the derivative is bounded by a constant times $(1+\|z\|^2)e^{-c\|z\|^2}$ for some~$c>0$, justifying differentiation under the integral. Integrating first in~$z_i,z_j$ leaves the density at $z_i=t_i,z_j=t_j$. Integrating over the remaining coordinates gives the formula.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:corr}]
Expand $\prod_h(a+m\ind\{Z_h\le t_h\})$. Only terms selecting both indicators~$i,j$ have expectations depending on~$R_{ij}$. Apply Lemma~\ref{lem:plackett} to the selected coordinates of each such term. Factoring out $m^2\phi_2(t_i,t_j;R_{ij})$ and summing gives the conditional expectation in \eqref{eq:plackett}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:threshold}]
Only the indicator in~$Q_i$ depends on~$t_i$. Its contribution to~$Q_C$ is
\[
 m\int_{-\infty}^{t_i}\!\phi(z)\,
 \E\left[\prod_{h\ne i}Q_h\,\middle|\,Z_i=z\right]\,dz.
\]
The conditional Gaussian has mean linear in~$z$ and a fixed positive definite covariance, so the integrand is continuous. Differentiating the upper limit proves the formula.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:comparison}]
For positive definite~$R,R'$ integrate \eqref{eq:plackett} along the segment joining them. Each term in the derivative along the segment is nonnegative. If $R_{ij}<R'_{ij}$, keeping just this pair and using~$Q_h\ge a$ gives
\[
 Q_C(\bt,R')-Q_C(\bt,R)\ \GE \
 m^2a^{k-2}\int_{R_{ij}}^{R'_{ij}}\phi_2(t_i,t_j;s)\,ds.
\]
Replace each endpoint~$M$ by $(1-\lambda)M+\lambda I$ and let~$\lambda\downarrow0$. The Gaussian laws converge weakly and the bounded product is continuous off the threshold hyperplanes, which have probability zero even in the singular case. Thus the expectations converge. For strictness, integrate over any fixed closed subinterval of positive length inside $(R_{ij},R'_{ij})$ for all sufficiently small~$\lambda$.
\end{proof}

\lead{The sign formula.} Integrating Lemma~\ref{lem:plackett} from independence for a standard Gaussian pair of correlation~$r$ gives
\[
 \Pr[X\le0,Y\le0] \EQ \tfrac14+\int_0^r\frac{ds}{2\pi\sqrt{1-s^2}}
 \EQ \tfrac14+\frac{\arcsin r}{2\pi}.
\]
By symmetry $\Pr[XY<0]=1-2\Pr[X\le0,Y\le0]=\arccos(r)/\pi$, also at~$r=\pm1$ by continuity.
\section{The Gaussian comparison on the pruned tree}\label{app:increments}
We prove Lemma~\ref{lem:increments}. The issue is how much randomness to share. Too little gives correlations smaller than those of the original Gaussian vector. Too much can make the probability that all~$k-1$ copies are false too large for the cut bound. We first give a very simple construction that achieves the required correlations and see on a six-variable example why we need to improve it.

\subsection{The covariance to be matched}\label{sec:cov-target}
As in Section~\ref{sec:outside}, write~$u=p_k$,~$Z=Z_k$ and~$c_i=\E[Z_i Z]$. The Gaussian vector of residuals~$(Z_i-c_i Z)_{i<k}$ is independent of~$Z$, since each residual has zero covariance with~$Z$. To simplify the covariance calculation, rescale the residuals by putting
\[
 V_i \EQ \frac{\sigma_i}{\sqrt{1-u}}(Z_i-c_iZ),\qquad
 Z_i \EQ c_i Z+\frac{\sqrt{1-u}}{\sigma_i}V_i.
\]
The variables~$V_i$ need not be independent of one another. We want the variables~$\widehat V_i=g_iG+h_i G_i+\xi_i$ in Section~\ref{sec:outside} to have the same variances and at least the same pairwise covariances.

For~$i,j<k$ let~$P_{ij}=\Pr[i,j\in S\mid k\notin S]$. In particular~$P_{ii}=z_i$. For distinct leaves~$i,j$,~$P_{ij}$ is the sum of the conditional probabilities along the common part of their paths. Thus~$P_{ij}=P_e$ for the first edge~$e$ on either path after the paths diverge. If~$P_{ij}>0$, then~$y_i=y_j$. Indeed, some node~$A$ of the pruned tree with~$\mu_C(A)>0$ contains both~$i$ and~$j$. By laminarity, any set of positive probability containing~$k$ that meets~$A$ must contain all of~$A$.

Conditional on~$k\in S$, the probability that both~$i,j$ belong to~$S$ is~$\min(y_i,y_j)$, since the sets of positive probability containing~$k$ are nested. Write
\[
 \Gamma_{ij} \EQ \frac{u}{1-u}\bigl(\min(y_i,y_j)-y_i y_j\bigr),\qquad
 x(y) \EQ \sqrt{\frac{u y(1-y)}{1-u}} .
\]
Thus~$\Gamma_{ii}=x(y_i)^2$. We claim that
\begin{equation}\label{eq:covariance}
\E[V_i V_j] \EQ \Gamma_{ij}+P_{ij}-z_i z_j.
\end{equation}
Indeed, conditioning on whether~$k\in S$ gives~$p_{ij}=u\min(y_i,y_j)+(1-u)P_{ij}$, where we set~$p_{ii}=p_i$. Using~$p_i=u y_i+(1-u)z_i$ and similarly for~$p_j$, we obtain
\[
 \begin{aligned}
 (1-u)\E[V_i V_j]
 &\EQ \sigma_i\sigma_j(R_{ij}-c_i c_j)\\
 &\EQ p_{ij}-p_i p_j-u(1-u)(y_i-z_i)(y_j-z_j)\\
 &\EQ u\big(\min(y_i,y_j)-y_i y_j\big)+(1-u)(P_{ij}-z_i z_j).
 \end{aligned}
\]
Dividing by~$1-u$ proves~\eqref{eq:covariance}.

\subsection{A first choice of the coefficients}
Measure the length of a path by the sum of its node weights. To specify the Gaussian increments, choose an increasing function~$\mathcal V_y(P)$ with~$\mathcal V_y(0)=0$. When the length increases from~$P_0$ to~$P_1$ at an internal node, give its increment variance~$\mathcal V_y(P_1)-\mathcal V_y(P_0)$. At every node of positive weight all descendant leaves have the same~$y$. At a node of weight zero take the increment to be zero, even if the descendants have different~$y$'s.

For distinct leaves the covariance of~$\widehat V_i,\widehat V_j$ is now~$g_i g_j+h_i h_j\mathcal V_y(P_{ij})$, with the second term zero if~$P_{ij}=0$. A natural first choice is
\[
 g_i \EQ x(y_i),\qquad h_i \EQ 1-z_i,\qquad
 \mathcal V_y(P) \EQ \frac{P}{1-P}.
\]
Indeed,~$x(y_i)x(y_j)\ge\Gamma_{ij}$ by Cauchy--Schwarz applied to the two truth indicators conditional on~$k\in S$. Also, for~$P=P_{ij}$,
\[
 (1-z_i)(1-z_j)\frac{P}{1-P}-(P-z_i z_j)
 \EQ \frac{(z_i-P)(z_j-P)}{1-P} \GE 0 .
\]
On the diagonal both comparisons are equalities. We can therefore take the last increment, at the leaf itself, multiplied by~$h_i$, as the private noise. Its variance is positive since the leaf has positive weight.

\lead{Where this loses too much.}
Take~$k=6$ and give each singleton probability~$1/10$ and the full set probability~$2/5$. Every marginal is~$1/2$ and every pair of distinct Gaussian variables has correlation~$3/5$. The pruned tree is a star with~$y_i=4/5$,~$z_i=1/5$ and~$P_e=0$. Thus~$b_{i,e}=b_0=1$ and the exponential weight is identically one. For the first choice above the correlation between two copies becomes
\[
 c_i^2+\frac{1-u}{\sigma_i^2}x(y_i)^2
 \EQ (3/5)^2+2(2/5)^2 \EQ 17/25 .
\]
The correlation with~$Z$ stays~$3/5$. The original probability~$Q_C$ is about~$0.11892$. The resulting upper bound is about~$0.13203$, exceeding~$1/8$. The choice below gives an upper bound of~$0.11925$. Thus even for a star the choice of~$g_i$ matters.

To check these numbers, let~$r$ be the correlation between copies and~$c=3/5$ their correlation with~$Z$. As all thresholds vanish,~\eqref{eq:integral} reduces to
\[
 \E\!\left[H\!\left(X\sqrt{\frac{r}{1-r}}\right)^5
 H\!\left(\frac{cX}{\sqrt{r-c^2}}\right)\right],\qquad X\SIM\N(0,1).
\]
Use~$r=3/5$,~$17/25$ and~$c^2+2g_i^2$, respectively. The grid of Section~\ref{sec:cut-check} with~$N=6$ gives the three values to the precision stated. For~$r=17/25$ a lower sum on~$[0,4]$ with step~$1/16$ already exceeds~$0.1262$.

\subsection{Choosing how much of the common normal to use}\label{sec:loadings}
First consider two leaves with the same~$y$ and no common path of positive weight. Write~$x=x(y)$. By~\eqref{eq:covariance}, we need~$g_i g_j\ge x^2-z_i z_j$. For any~$0\le v<1$ we have the identity
\[
 \frac{x-vz_i}{\sqrt{1-v^2}}\cdot\frac{x-vz_j}{\sqrt{1-v^2}}
 -(x^2-z_i z_j)
 \EQ \frac{(vx-z_i)(vx-z_j)}{1-v^2} .
\]
This suggests~$g=(x-vz)/\sqrt{1-v^2}$ for a leaf with~$z\le vx$. If the two values of~$z$ lie on opposite sides of~$vx$, the right side is negative. We therefore modify the choice for~$z>vx$. We will also have to handle different values of~$y$ and paths of positive common weight.

\lead{The coefficients.}
Fix a leaf and suppress its subscript. Recall~$d=s/(1-u)$. Put
\[
 v \EQ 2\sqrt s+\tfrac13(1-u)y,\qquad
 \omega \EQ \sqrt{1-v^2},\qquad
 \nu \EQ \min\!\left(x,\frac{2s}{\sqrt{u(1-u)}}\right).
\]
The role of~$\nu$ is to allow us to decrease~$x$ as we decrease~$z$. For every pair of leaves, including~$i=j$, we have
\[
 \nu_i x(y_j)\LE d,\qquad \nu_i\LE2\sqrt s\LE v_j .
\]
The first follows from~$x(y_j)\le\tfrac12\sqrt{u/(1-u)}$. For the second, if~$u\le3/4$, use~$\nu_i^2\le\nu_i x(y_i)\le d\le4s$. Otherwise~$\nu_i^2\le4sd/u<4s$ since~$d\le1/(k-1)\le1/5$.

When~$z>vx$, move~$(x,z)$ in direction~$(-\nu,-1)$ until the second coordinate is~$v$ times the first. Otherwise leave the point unchanged. The distance moved in the second coordinate and the resulting coefficients are
\begin{equation}\label{eq:coefficients}
 \boxed{\quad w \EQ \frac{(z-vx)^+}{1-\nu v},\qquad
 g \EQ \frac{x-vz+(v-\nu)w}{\omega},\qquad h \EQ 1-w.\quad}
\end{equation}
When~$y=0$ we recover~$g=0$,~$h=1-z$. The choice of~$v$ is designed to keep the excess variance in the preceding identity below the contribution of a singleton. We prove at the end of this appendix that
\begin{equation}\label{eq:loading}
 v \LT 0.7,\qquad \bigl((vx-d)^+\bigr)^2 \LT d(1-v^2).
\end{equation}

Write~$\widetilde x=x-\nu w$ and~$\widetilde z=z-w$ for the new coordinates. Since~$x\ge\nu z$, we have~$0\le w\le z<1$ and~$\widetilde x\ge0$. For every~$j$,
\[
 \nu_j \widetilde x\LE \widetilde z\LE v\widetilde x.
\]
Indeed, if~$w=0$ use~$\nu_j x\le d\le z$, and otherwise use~$\widetilde z=v\widetilde x$. In particular,
\[
 g\EQ\frac{\widetilde x-v\widetilde z}{\omega}\GE0,\qquad
 \kappa\DEQ\frac{v\widetilde x-\widetilde z}{\omega}\EQ\frac{(vx-z)^+}{\omega}\GE0,\qquad
 \kappa w\EQ0 .
\]
We shall use the identities~$g-v\kappa=\omega \widetilde x$ and~$\kappa-vg=-\omega \widetilde z$.

\lead{A consequence of concavity.}
We use the following observation twice. Let~$a>0$ and let~$f$ be a nonnegative concave function on~$[0,a]$. For~$0\le x\le y\le a$ we have
\[
 (a-x)f(y) \GE (a-y)f(x).
\]
Indeed, the graph of~$f$ lies above the chord joining~$(x,f(x))$ and~$(a,f(a))$, and~$f(a)\ge0$. We first use this observation for the part of the covariance coming from the sets containing~$k$. In Section~\ref{sec:variance} we use it for the common part of two paths in the pruned tree.

\subsubsection*{The first chord}
Order the leaves so that~$y_i\le y_j$. Then~$v_i\le v_j$ and~$\omega_j\le\omega_i$. For fixed~$u$,~$v$ is affine in~$y$ and~$0\le v\le2\sqrt{12/256}+1/3<1$ even outside the feasible range of~$y$. Thus~$1-v^2$ is nonnegative and concave on~$[0,1]$. The chord inequality with~$a=1$ at~$y_i,y_j$ gives the first of the following inequalities.
\[
 (1-y_i)\omega_j^2 \GE (1-y_j)\omega_i^2,\qquad
 \omega_i\Gamma_{ij} \LE \omega_j x(y_i)x(y_j).
\]
To obtain the square of the second, multiply the first by~$u^2y_i^2(1-y_j)/(1-u)^2$ and use~$y_i^2\le y_i y_j$ on the left. This argument also covers~$x(y_i)x(y_j)=0$.

Substitute~\eqref{eq:coefficients} for leaf~$i$. Replacing~$v_i$ by~$v_j$ on the right can only decrease the expression, since all four factors~$\widetilde x_i,\widetilde z_i,g_j,\kappa_j$ are nonnegative. Thus
\[
\begin{aligned}
 \omega_i(g_i g_j-\kappa_i\kappa_j)
 &\EQ \widetilde x_i(g_j-v_i\kappa_j)+\widetilde z_i(\kappa_j-v_i g_j)\\
 &\GE \widetilde x_i(g_j-v_j\kappa_j)+\widetilde z_i(\kappa_j-v_j g_j)
 \EQ \omega_j(\widetilde x_i\widetilde x_j-\widetilde z_i\widetilde z_j).
\end{aligned}
\]
Moving the two points one at a time can only increase the last difference of products. Indeed,
\[
 \widetilde x_i\widetilde x_j-\widetilde z_i\widetilde z_j-(x(y_i)x(y_j)-z_i z_j)
 \EQ w_i(z_j-\nu_i x(y_j))+w_j(\widetilde z_i-\nu_j \widetilde x_i) \GE 0,
\]
by the two bounds~$\nu_i x(y_j)\le d\le z_j$ and~$\nu_j \widetilde x_i\le \widetilde z_i$. Combining the inequalities gives
\[
 g_i g_j \GE \kappa_i\kappa_j+
          \frac{\omega_j}{\omega_i}(x(y_i)x(y_j)-z_i z_j) \GE \Gamma_{ij}-z_i z_j.
\]
This proves the comparison when~$P_{ij}=0$.

\subsubsection*{The remaining covariance}
If~$P_{ij}>0$ then~$y_i=y_j$, so~$x,v,\nu,\omega$ are common to both leaves. Replacing~$v_i$ by~$v_j$ now gives equality. Put~$M=1-\nu^2$ and~$Y_i=z_i-\nu x$. Expanding~$\widetilde x_i\widetilde x_j-\widetilde z_i\widetilde z_j$ gives
\begin{equation}\label{eq:shared}
g_i g_j \EQ x^2-z_i z_j+Y_i w_j+Y_j w_i-Mw_i w_j+\kappa_i\kappa_j .
\end{equation}

\subsection{Variance bounds for the increments}\label{sec:variance}
For fixed~$y$ put
\[
 A \EQ (v-\nu)x,\qquad \Delta \EQ 1-\nu v,\qquad w(t) \EQ (t-A)^+/\Delta.
\]
Then~$w_i=w(Y_i)$. At any cut on the path to~$i$ we have
\[
 0 \LE P \LE z_i-d \LE Y_i \LE Mz_i \LT M,
\]
since~$\nu x\le d$ and~$x\ge\nu z_i$. Also~$A+\Delta-M=(v-\nu)(x-\nu)\ge0$. Thus~$1-w(t)$ is nonnegative and concave on~$[0,M]$, and positive for~$t<M$.

\subsubsection*{Choosing the cumulative variance}
A shared path of length~$P$ contributes~$h_i h_j\mathcal V_y(P)$ to the covariance. To see how to choose~$\mathcal V_y(P)$, formally set~$Y_i=Y_j=P$ in~\eqref{eq:shared} and omit~$\kappa_i\kappa_j$. This suggests matching the required covariance by solving
\[
 2P w(P)-M w(P)^2+(1-w(P))^2\mathcal V_y(P) \EQ P.
\]
The values~$Y_i=Y_j=P$ need not be feasible. We use them only to motivate the choice
\begin{equation}\label{eq:increments}
\boxed{\quad \mathcal V_y(P) \EQ P+(M-P)\theta^2,\qquad
 \theta \EQ \frac{w(P)}{1-w(P)}.\quad}
\end{equation}
\subsubsection*{The second chord}
For~$0\le P\le\min(Y_i,Y_j)$, apply the chord inequality to~$1-w(t)$ with~$a=M$ at~$P,Y_i$. Since~$h_i=1-w(Y_i)$, this gives
\[
 (M-P)h_i \GE (M-Y_i)(1-w(P)).
\]
Together with the monotonicity of~$w$ this yields
\[
 0 \LE e_i \DEQ 1-\frac{h_i}{1-w(P)} \EQ w_i-h_i\theta
       \LE \frac{Y_i-P}{M-P},
\]
and similarly for~$j$. Now~\eqref{eq:shared} and~\eqref{eq:increments} give
\[
\begin{aligned}
 &g_i g_j+z_i z_j+h_i h_j\mathcal V_y(P)-x^2-P\\
 &\quad \EQ \kappa_i\kappa_j+(Y_i-P)w_j+(Y_j-P)w_i
             -(M-P)(w_iw_j-h_i h_j\theta^2)\\
 &\quad \GE \kappa_i\kappa_j+(M-P)e_i e_j \GE 0.
\end{aligned}
\]
The last step uses~$e_iw_j+e_jw_i-w_iw_j+h_i h_j\theta^2=e_i e_j$. Taking~$P=P_{ij}$ proves the required comparison. On the diagonal~$i=j$ at~$P=Y_i$ the displayed difference equals~$\kappa_i^2$ exactly.

\subsubsection*{Why the increments exist}
We show that~$\mathcal V_y$ is strictly increasing up to~$Y_i$. We have $\mathcal V_y(P)=P$ for~$P\le A$. Otherwise put~$r=w(P)$ and $c=(A+\Delta-M)/\Delta$. Differentiating gives
\[
 \mathcal V_y'(P) \EQ \frac{1-(1+2c)r}{(1-r)^3},\qquad
 r+c \LE w_i+c \EQ \frac{z_i-\nu(v+x-\nu)}{1-\nu v} \LE z_i .
\]
By \eqref{eq:domain}, $z_i\le u/(1-u)$ and $z_i\le1-4s/(1-u)$. Since~$s\ge3/256$, these imply $z_i\le 1-\tfrac{12}{256}(1+z_i)$, hence $z_i\le61/67$. Therefore
\[
                (1+2c)r \LE (1+2z_i-2r)r \LE (1+2z_i)^2/8 \LT 1 .
\]

\subsubsection*{The variance at a leaf}
Let~$P$ now be the total internal path length to a leaf. On the diagonal we need total variance~$x^2+z-z^2$. By the equality at~$Y=z-\nu x$, the variance left for the private noise is
\[
 x^2+z-z^2-g^2-h^2\mathcal V_y(P)
 \EQ \nu x+h^2\bigl(\mathcal V_y(Y)-\mathcal V_y(P)\bigr)-\kappa^2.
\]
If~$w>0$, then~$\kappa=0$. Either~$\nu x>0$ or~$x=0$ and~$Y=z>P$, so strict monotonicity gives positive variance in both cases. If~$w=0$, then~$P\le Y\le A$ and~$h=1$. The right side is~$z-P-\kappa^2>0$ since
\[
 \kappa^2 \EQ \frac{(vx-z)^2}{1-v^2} \LT d \LE z-P
\]
by~\eqref{eq:loading} and~\eqref{eq:domain}. The argument applies to every~$P$ in~\eqref{eq:domain}, even if the cut does not arise from a tree. Taking the private noise to have exactly the remaining variance completes the construction in Lemma~\ref{lem:increments}, subject to~\eqref{eq:loading}.

\subsection{The two bounds on the coefficient \texorpdfstring{$v$}{v}}
It remains to prove~\eqref{eq:loading}. Put~$r=\sqrt s$ and~$t=(1-u)y$, so~$v=2r+t/3$. Here~$3/28\le r\le1/4$. By~\eqref{eq:domain},~$uy+s\le p\le u$, and hence
\[
 t \LE (1-u)(1-s/u) \LE (1-r)^2,\qquad
 v \LE 2r+\tfrac13(1-r)^2 \LE 11/16 \LT 0.7 .
\]
The bound on~$t$ uses~$u+s/u\ge2r$. It remains to show that~$vx<d+\sqrt{d(1-v^2)}$. Multiply by~$\sqrt{1-u}$. The first term on the right becomes~$s/\sqrt{1-u}\ge r^2$. Moreover,
\[
 uy(1-y) \EQ (y-t)(1-y) \LE \tfrac14(1-t)^2,\qquad
 \sqrt{1-v^2} \GE 1-\tfrac35v^2,
\]
where we used~$1+\sqrt{1-v^2}>5/3$. It therefore suffices to prove
\[
 \tfrac12v(1-t) \LT r^2+r(1-3v^2/5).
\]
After substituting~$t=3(v-2r)$, this becomes
\[
 (3-6r/5)v^2-(1+6r)v+2r(1+r) \GT 0.
\]
The leading coefficient is positive. The discriminant is
\[
 1-12r+\bigl(12+\tfrac{48}5(1+r)\bigr)r^2
     \LE 1-12r+24r^2 \LE -1/98.
\]
For the last step use convexity and the two endpoints~$3/28$ and~$1/4$.

\section{The exponential weight and the normal integral}\label{app:weight}
Section~\ref{sec:multiplier} uses the same multiplier~$\Psi$ for every cut of a given tree. We first explain how we chose its form, then give the formulas used to evaluate~\eqref{eq:integral}.

\lead{Balancing two cuts.}
For fixed~$u$ consider two cuts, denoted by~$+$ and~$-$, in the same row, with~$J_+>0>J_-$. Write~$L_\pm=\E[U_\pm^{k-1}\mid Z,G]$ and~$F_\pm=\E[W_kL_\pm e^{J_\pm\Psi}]$. For~$\theta=-J_-/(J_+-J_-)$, H\"older gives
\[
 \max(F_+,F_-) \GE F_+^\theta F_-^{1-\theta}
       \GE \E[W_k L_+^\theta L_-^{1-\theta}].
\]
Ignoring the moment bound in~\eqref{eq:remove-weight}, the choice~$\Psi=(\log L_- -\log L_+)/(J_+-J_-)$ makes the integrands identical and attains both bounds. The logarithms exist since~$U_\pm\ge a$.

\lead{Why the square of the sum?}
For all cuts together we want the exponential change of measure to preserve Gaussianity while keeping the second moment small. Among concave quadratic parts with a prescribed mixed term~$-bZG$, where~$b>0$, consider~$-(AZ^2+2bZG+CG^2)/2$. Concavity gives~$A,C\ge0$ and~$AC\ge b^2$. The variance of this quadratic part is
\[
 \tfrac12(A^2+C^2+2b^2) \GE 2b^2,
\]
with equality only for~$A=C=b$. Thus, for given mean, linear terms and mixed term, the square~$-b(Z+G)^2/2$ minimizes the unweighted second moment in this class. This motivates the form of~$\Psi$. Section~\ref{sec:cut-check} checks the weighted bound~\eqref{eq:remove-weight} separately.

The factor~$\theta_k=2^{6-k}$ in Section~\ref{sec:multiplier} continues the relative sizes~$1,1/2,1/4$ of the ordinary singleton cutoffs at lengths six, seven and eight. The factor~$26-k$ makes the multiplier vanish at length~$26$, where the independent flips alone suffice.

\subsection{Completing the square}
For a fixed leaf and cut recall~$J=b_{i,e}-b_0$. Write~$X_\pm=(Z\pm G)/\sqrt2$ and~$a_\pm=(a_Z\pm a_G)/\sqrt2$. Then~$X_+,X_-$ are independent standard normals and
\[
 \Psi \EQ \tau+a_+X_++a_-X_-+\chi X_+^2.
\]
We have~$D_0=1-2J\chi\ge421/821$. Multiplying the density by~$\exp(J\Psi)$ and completing two squares gives a measure of total weight
\[
 S_J \EQ \frac1{\sqrt{D_0}}\exp\left(J\tau+
             \frac{J^2}{2}\left(\frac{a_+^2}{D_0}+a_-^2\right)\right).
\]
After normalization, the three independent normals have laws
\[
 X_+ \SIM \N(Ja_+/D_0,1/D_0),\qquad X_- \SIM \N(Ja_-,1),
 \qquad N \SIM \N(0,1).
\]
Returning to~$Z,G$, put~$f=J\chi/D_0=(1/D_0-1)/2$. Their means are
\[
 \mu_Z \EQ J(a_Z+f(a_Z+a_G)),\qquad
 \mu_G \EQ J(a_G+f(a_Z+a_G)),
\]
with both variances equal to~$1+f$ and covariance~$f$. Equivalently, the normalizing constant is
\[
 S_J \EQ \exp\big(J[\tau+(a_Z\mu_Z+a_G\mu_G)/2]\big)/\sqrt{D_0}.
\]

\subsection{The parameters of the integral}
Recall that~$\Xi=cZ+\gamma G+\zeta N$ is the common part of the leaf score. Its mean under the new law is~$c\mu_Z+\gamma\mu_G$ and its variance is
\[
 R+\Lambda \EQ \frac{(c-\gamma)^2}{2}+\frac{(c+\gamma)^2}{2D_0}+\zeta^2,
 \qquad \Lambda \EQ f(c+\gamma)^2.
\]
To interpret~$U_{i,e}^{\,k-1}$ take~$k-1$ copies of the score with this common part and independent residuals of variance~$1-R$. Each copy has variance~$1+\Lambda>0$. After standardization, the adjusted thresholds for a copy and for~$Z$ are~$T',U'$. Let~$r$ be the correlation between copies and~$c'$ the correlation of a copy with the score of~$x_k$. The means enter with plus signs because the event in~$W_i$ is~$t_i+\widehat Z_i\ge0$. We obtain
\begin{align*}
 T'&\EQ \frac{t(1-2p)+c\mu_Z+\gamma\mu_G}{\sqrt{1+\Lambda}},\qquad
 U' \EQ \frac{t_k+\mu_Z}{\sqrt{1+f}},\\
 r&\EQ \frac{R+\Lambda}{1+\Lambda},\qquad
 c' \EQ \frac{c+f(c+\gamma)}{\sqrt{(1+f)(1+\Lambda)}}.
\end{align*}
We have~$r<1$ by the positive private variance. Also~$r>0$. Indeed, if~$x>0$ then~$\widetilde x\ge x(1-w)>0$ by the construction in Appendix~\ref{app:increments}, so~$g\ge\omega\widetilde x>0$ and~$\gamma>0$. If~$x=0$, then~$y=0$ since~$y=1$ would give~$p>u$. In this case~$c<0$.
As~$X$ is the standardized common part of every copy,~$c'=\sqrt r\,\rho$. Hence~$\rho=c'/\sqrt r$ and~$(c')^2\le r$. These are all the parameters of~\eqref{eq:integral}.

Equality~$|\rho|=1$ requires~$\Xi$ to be a linear function of~$Z$. The joint law of~$Z,G,N$ is nonsingular, so this occurs precisely when~$\gamma=\zeta=0$, equivalently~$y=P=0$. Then~$c<0$ and~$\rho=-1$. For example,~$u=1/2$,~$z=1/4$ and~$y=P=0$ satisfy~\eqref{eq:domain} for every row in Section~\ref{sec:cut-check}.

\end{document}